\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=245mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Je\'smanowicz's equation]{Je\'smanowicz's equation for integer right triangles\\
Runge certificates and dihedral height bounds}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.jesmanowicz-equation-runge-height-bounds}{alphaXiv preprint}, 15 December 2026}
\subjclass[2020]{Primary 11D61. Secondary 11D41, 11D09, 11G50, 11Y50}
\keywords{Je\'smanowicz's conjecture, Pythagorean triples, exponential Diophantine equations, Runge's method, spectral heights}
\hypersetup{pdftitle={Jeśmanowicz's equation for integer right triangles. Runge certificates and dihedral height bounds},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, II}}
\begin{document}
\begin{abstract}
We study $X^t+Y^s=W^z$ on integer right triangles $X^2+Y^2=W^2$.
For every bound on $z$, the solutions other than $s=z=t=2$ form an
effectively computable finite set, with no a priori bound on the sides
or their common divisor. A norm at infinity gives the same finiteness
for a class of perturbed polynomial systems of arbitrary degree.
For several simultaneous equations we also bound the absolute
height over arbitrary number fields if a fixed fraction greater
than one half of the archimedean height of $W$ lies at embeddings
with positive real coordinates.
Two uniform exclusions leave only 56 of 114 signatures requiring
Runge certificates to rule out all exceptions with $z\le8$.
The exclusion through $z=3$ uses no search.
A separate argument, conditional on a dihedral height comparison and
its local tests, reduces every nonprimitive exception to 31 signatures
in this range. For primitive triples we give two conditional routes.
One uses Beal's assertion together with the comparison. The other uses
the comparison also in the orientation given by the smaller leg power.
We include a separate elementary elimination of the fourteen primitive
signatures arising after the height reduction.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, II}{Je\'smanowicz's equation for integer right triangles}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
A Pythagorean identity provides a solution with three equal
exponents. Multiplying its three entries by the same integer
preserves that solution, but changes the divisibility constraints
on every possible second solution. We study these constraints
before applying a height estimate.

Fix positive coprime integers $a,b$ with $a^2+b^2=c^2$, and let $n$ be a positive integer. Je\'smanowicz~\cite{J} asked whether
\begin{equation}\label{eq:base}
 (an)^x+(bn)^y=(cn)^z,\qquad x,y,z\in\mathbb Z_{>0},
\end{equation}
forces $x=y=z=2$. We call any other solution an exception. A triple with $n=1$ is primitive. Parts of the literature use the term exceptional for a smaller class, for instance solutions with all three exponents even.

Le, Scott and Styer~\cite{survey} discuss the problem in the wider setting of purely exponential equations. Ghadermarzi~\cite{G} treats even exponents with one Pythagorean parameter large compared with the other. Styer~\cite[Theorem 4.1]{St} settles the primitive case when either leg is at most $10^6$. For multiples, Fujita and Le~\cite{FL} describe the earlier exponent-order restrictions and prove results for a family of parameters using linear forms in logarithms. We give direct proofs of the exponent restrictions used here. Our small-base computation covers a bounded exponent range after a height argument and is independent of the computation in~\cite{St}.

Put $t=\max(x,y)$ and $s=\min(x,y)$. Write $d,e$ for the primitive
legs carrying $t,s$, respectively, choosing either order in a tie.
The ordered signature is $(s,z,t)$. The \emph{full} sides
$X=nd$, $Y=ne$ and $W=nc$ satisfy
\begin{equation}\label{sys}
 X^2+Y^2=W^2,\qquad X^t+Y^s=W^z,\qquad 1\le s\le t.
\end{equation}
Conversely, in any integer solution the common divisor $n=\gcd(X,Y)$
divides $W$ because $n^2\mid W^2$. Dividing the three sides by $n$
recovers the primitive triangle, so the two formulations are equivalent.

\subsection{Bounded exponents}
Our first two results are independent of the height estimates.
\begin{theorem}[Effective finiteness]\label{eff}
For each integer $Z\ge1$ the exceptions to \eqref{sys} with $z\le Z$
form an effectively computable finite set.
\end{theorem}
\begin{theorem}[Unrestricted sides, bounded exponent]\label{eight}
There are no exceptions to \eqref{sys} with $z\le8$.
\end{theorem}
The second theorem is computer-assisted. The finite interval is measured by
$W$, the entire hypotenuse. The certificates at infinity account for every
larger $W$, including arbitrary changes of scale. Two results below
are independent of that verification. In an exception with $a=z-s>0$,
Proposition~\ref{prop:wedge} gives
\[
 1<\frac tz<2-\frac{2}{a+2},\qquad
 \frac tz\ne\frac{2k}{k+1}\quad(k\in\mathbb Z,\ k\ge2).
\]
Here and in that proposition $a$ denotes a gap of exponents, independently
of the notation for the legs in~\eqref{eq:base}. Theorem~\ref{thm:weighted}
extends the finiteness argument to two simultaneous polynomial
equations with lower weighted terms. In Theorem~\ref{thm:many}
we allow arbitrarily many equations of different scales and use
the same norm obstruction to build an auxiliary function with
enough vanishing to control the other conjugates. In particular,
for each $s<z<t$ we obtain an absolute height bound for
totally positive algebraic integer solutions of~\eqref{sys},
uniformly in the field.

\subsection{The conditional results}
We distinguish two inputs in the work of OpenAI. The first is Beal's assertion over the integers~\cite[Theorem~1.1]{B}
\[
 \mathsf{B}\qquad
 u^i+v^j=w^k,\quad u,v,w>0,\quad i,j,k\ge3
 \quad\Longrightarrow\quad \gcd(u,v,w)>1.
\]
The second input, denoted by $\mathsf{D}$, is the height comparison and local calculus on the degree-six cover in~\cite[\S\S3--6]{B}, specified in Section~\ref{sec:height}. Its global part is the application in~\cite[\S4.1]{B} of the
absolute spectral height inequality and the unrestricted weights
theorem for nonrational marks~\cite[Theorems~2.1 and 3.3]{H}.
The formalization guide~\cite{Lean} describes a separate Lean proof
of $\mathsf B$. Its stated scope does not cover the spectral theorems.
We treat $\mathsf D$ as an additional hypothesis.

We use $\mathsf D$ for sums obtained from $s<z$ by removing the common
power of $n$ as in Lemma~\ref{lem:normal}. Write $\mathsf D^+$ when the
same comparison and local tests are available also for primitive sums with
$s>z$, taking the smaller of the two leg powers as the unmeasured term.
The extra application has the same smallest-term convention as the
comparison of~\cite[(4.5)--(4.6)]{B}. The superscript records its domain
of use.

\begin{theorem}[Uniqueness]\label{thm:all}
The following implications hold for~\eqref{eq:base}.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For every $n>1$, $\mathsf D$ implies that $(2,2,2)$ is the only solution.
\item For $n=1$, $\mathsf D$ excludes exceptions with $s\le2$.
Beal's assertion $\mathsf B$ and $\mathsf D$ together imply uniqueness
for every $n$. For the all-even primitive case $\mathsf B$ alone suffices.
\item The hypothesis $\mathsf D^+$ implies uniqueness for every $n$
without a separate invocation of $\mathsf B$.
\end{enumerate}
\end{theorem}
The reduced exponent lists also admit a useful description before one
uses the certificates. A divisor $u$ of $e$ is unitary if $\gcd(u,e/u)=1$.

\begin{proposition}[Primitive reduction]\label{thm:prim}
Suppose $n=1$, $s\le2$ and $\mathsf D$ holds. An exception would require
$c>10^6$, $\gcd(t,z)=1$, $z+3\le t<2z$, and either $s=1$, $3\le z\le8$ or
$s=2$, $3\le z\le5$. The fourteen resulting signatures can all be
excluded by integral remainders and congruences.
\end{proposition}

\begin{proposition}[Reduction for arbitrary multiples]\label{thm:mult}
Assume $\mathsf D$. If $n>1$ and~\eqref{eq:base} has an exception, then $c>20\,000$, $s<z<t<2z$ and $\gcd(t,z)=1$. Its signature belongs to the following list.
\begin{center}
\begin{tabular}{cclc}
\toprule
$s$ & $z$ & restriction on $t$ in addition to the above & count\\
\midrule
1 & $3,\ldots,8$ & none & 20\\
2 & $3,4,5$ & none & 8\\
2 & 6 & $7$ & 1\\
3 & 6 & $7$ & 1\\
4 & 8 & $9$ & 1\\
\bottomrule
\end{tabular}
\end{center}
In particular, the common divisor $n$ can vary arbitrarily in the assertion that $z\ge9$ is impossible. The last two rows require a factorization $e=e_1 n$ with $\gcd(e_1,n)=1$.
\end{proposition}

This reduction alone bounds the exponent triples only. For example, for $s=1$ the scale determines a unitary divisor $n^{z-1}$ of the leg $e$ and the base $c$ remains unbounded.

\subsection*{Relation to earlier and concurrent work}
The two ways of truncating this problem give different infinite
families. For example, Wu~\cite{Wu26} treats primitive parameters
$u>v$ with $2\parallel uv$ and $v\le200$ in the usual parametrization
$(u^2-v^2,2uv,u^2+v^2)$. This parameter condition and the leg bound
in~\cite[Theorem~4.1]{St} still allow arbitrary exponents in their hypotheses.
Conversely, fixing the exponent of the hypotenuse here leaves both
parameters and the common multiplier unrestricted. The effective
finiteness assertion and the exclusion through $z=8$ have this
scope even for multiples. For unrestricted $z$ the two height
reductions require the additional inputs stated above. In the
uniform exclusion one boundary configuration is precisely the
primitive family with Euclidean parameter one settled by Lu~\cite{Lu}.
We invoke his theorem only for that configuration. The modulus
$c+e$ already occurs in Le's exclusion of an exponent tie
\cite[proof of the theorem, Case I]{Le99}. For unequal exponents
we keep the gap $z-s$ and estimate the full difference $W-Y$.

\subsection{Proof strategy and dependencies}
Section~\ref{sec:basic} separates exponent orders by elementary
arguments. For $s<z<t$ the positive branch at infinity has
$X\sim W^{z/t}$ and $Y\sim W$. Its degree exceeds the number of
conjugates detected by this leading term. This supplies the dimension
inequality in Runge's method~\cite{BT}. Sections~\ref{sec:branch}--\ref{sec:certs}
first prove effective finiteness and then verify a finite family of
integer polynomials. In the general system the obstruction to minimal
degree is the leading coefficient of the norm of $W-Y$. In the
triangle problem itself, reducing modulo the primitive sum $c+e$
gives a distinct obstruction before any Runge calculation. A polynomial of absolute value below one must
vanish at an integer solution. Near possible real zeros we therefore
test the discrete hypotenuse values themselves.

The complementary argument works with $c$ and $n$ separately. Dividing
by the smallest power of $n$ splits $e$ into two coprime factors. One
absorbs the scale and the other becomes the small term of a primitive
sum. A first ordering of the two large terms on the dihedral cover
bounds $z$ by $19$. Exact enumeration then removes $c\le10^6$ in the
primitive problem with $s\le2$ and $c\le20\,000$ for multiples. The
second ordering exploits the larger exponent on $d$.

Sections~\ref{sec:prim} and~\ref{sec:multiples} give the respective
reductions. For primitive triples one can either apply
Theorem~\ref{eight} or finish with a binomial expansion and two
congruence arguments. For multiples the scale can still vary after
the reduction. Passing to the full sides brings all 31 signatures into
Theorem~\ref{eight}. Finally Section~\ref{sec:combine} treats the
remaining primitive triples by either of the hypotheses in
Theorem~\ref{thm:all}.

\subsection{Notation and numerical bounds}
The symbols $(u,v)$ and $\gcd(u,v)$ both denote the greatest common
divisor when used arithmetically. Every logarithm is natural. Terminating decimals stand for rational numbers. The valuation $v_p$ satisfies $v_p(p)=1$. Put $\operatorname{rad}(q)=\prod_{p\mid q}p$ for positive $q$, including $\operatorname{rad}(1)=1$.
For logarithmic inequalities we use $q=(x_0-1)/(x_0+1)$ for $x_0\ge1$
and the rational bounds
\[
 0\le\log x_0-2\sum_{j=0}^{N-1}\frac{q^{2j+1}}{2j+1}
 \le\frac{2q^{2N+1}}{(2N+1)(1-q^2)} .
\]
The error estimate follows by integration of a geometric series.
We take $N=60$ after factoring large arguments, for instance
$\log(20\,000)=\log2+4\log10$.

\section{Exponent orders and the split leg}\label{sec:basic}

\begin{lemma}[Orders]\label{order}
Every exception satisfies $2\le z<t<2z$ and $s\ne z$. If $s>z$,
then $W\le2^{(z+1)/2}$ and $n=1$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{order}]
The primitive legs are at least three and $c\ge5$. Either leg $d$ satisfies $d^2=(c-e)(c+e)>c$. The primitive hypotenuse $c$ is odd and prime to $3$ by the possible squares modulo $4$ and $3$. The even leg is divisible by four, by reduction modulo eight.

Since $a+b>c$, the exponent $z=1$ is impossible. For $z=2$, if $s\ge2$ the only solution follows from strict monotonicity. For $z\ge3$, one has $a^z+b^z<c^z$ by comparison with the squares of $a/c,b/c$, so $t>z$. At $z=2$ with $s=1$, one also needs $t>z$.

Since $X^2=(W-Y)(W+Y)>W$ and $X^t<W^z$, we obtain $t<2z$.
If $s>z$, the larger of the two full legs contributes at least
$(W/\sqrt2)^{z+1}$ to $W^z$, which gives the bound on $W$.

If $s=z$, then
\[
 d^t n^{t-z}=c^z-e^z\mid c^{2z}-e^{2z}.
\]
At each $p\mid d$, the valuation of the last difference is $2v_p(d)+v_p(z)$ by lifting the exponent applied to $c^2,e^2$. At $p=2$ these two squares are $1$ modulo eight, so the same formula holds. Indeed a factor of $p$ in the exponent raises the valuation by one by binomial expansion, and a prime-to-$p$ factor leaves it unchanged. Thus $d^{t-2}\mid z$, whereas $d^{t-2}\ge3^{z-1}>z$.

Suppose now $n>1$. If $t>s>z$, then
\[
 c^z=n^{s-z}(d^tn^{t-s}+e^s).
\]
Each prime of $n$ divides $c$ and the parenthesis is a unit there. Writing $c=c_1 c_2$ with $c_2$ the full part supported on $n$, we obtain $n^{s-z}=c_2^z$ and $c_1^z\ge d^s+e^s>(c/2)^z$. This contradicts $c_2\ge2$.
If $t=s>z$, then $d^t+e^t$ divides $c^z$. At a prime dividing this sum, $d/e$ has order four modulo that prime, since its square is $-1$ and the prime divides the odd number $c$. Thus $t\equiv2\bmod4$ and $t\ge6$. Lifting the exponent in $(d^2)^{t/2}+(e^2)^{t/2}$ shows $d^t+e^t\mid c^2(t/2)$, impossible since
\[
 d^t+e^t\ge(c/\sqrt2)^t>c^2(t/2)
\]
for $c\ge5$, $t\ge6$ (the last inequality increases in strength with $t$).

\end{proof}

\begin{lemma}[Split leg]\label{lem:normal}
In an exception with $s<z$, put $g=t-z$. Then
\begin{gather}
 3\le z<t<2z,\qquad 1\le s<z,\label{eq:orders}\\
 e=e_1e_2,\quad (e_1,e_2)=1,\quad e_2^s=n^{z-s},\qquad
 d^t n^g+e_1^s=c^z .\label{eq:norm}
\end{gather}
For $n=1$ one has $e_2=1$. The three terms of the last equality are pairwise coprime.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:normal}]
Now $s<z<t$. Define $g=t-z$ and let $e_2$ be the product of
the full prime powers of $e$ at primes dividing $n$. Put $e_1=e/e_2$. Division by $n^s$ gives $e^s=n^{z-s}(c^z-d^t n^g)$. Each prime of $n$ divides $e$, hence is prime to $c$ and does not divide the parenthesis. This proves~\eqref{eq:norm} with $e_2$ the full part of $e$ supported on $n$. Coprimality follows from the primitive triple and the split. Since $d^2>c$ and $d^t<c^z$, necessarily $t<2z$.

It remains to exclude $z=2$. Then $t=3$, $s=1$, $e_2=n$, and $d^3n+e_1=c^2$. Modulo $d^2$ we get $e_1\equiv e^2$, hence $d^2\mid en-1$. Write $en-1=kd^2$ and $v=c-e$. We have $k\ge1$, $d^2=v(2e+v)$, and
\[
 e(n-2vk)=v^2 k+1,\qquad k<n/(2v).
\]
But $d<c^{2/3}$ gives $e>c/2$, and $vn<c^2/(d(c+e))<2c/9$. Thus $0<v^2k+1<c/9+1<e$, a contradiction.
\end{proof}

\begin{lemma}[Spacing]\label{lem:spacing}
In~\eqref{eq:norm}, if $h=(t,z)>1$ then $s>z-z/h$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:spacing}]
Since $h\mid g$, the two large terms are $h$th powers. Their positive difference is at least $c^{z-z/h}$ by factoring a difference of $h$th powers, whereas $e_1^s<c^s$.
\end{proof}
For $s\le2$ a divisor $h\ge2$ would imply $s>z/2$, impossible
for $z\ge4$. For $z=3$ the only possible nontrivial divisor is
$h=3$ and the strict inequality would give $s>2$ again. Thus
$\gcd(t,z)=1$. When $n=1$ and $x,y,z$ are even, $\mathsf B$ excludes $s\ge3$
since $z\ge2$ and $z=2$ would force $t=3$ in an exception.
With $s\le2$ we have $s<z$ and the spacing result contradicts the
evenness of $t,z$. This establishes the all-even assertion of
Theorem~\ref{thm:all}.

\subsection{Two uniform exclusions without a search}
\begin{proposition}\label{prop:wedge}
For an exception with $s<z$, put $a=z-s$ and $k=t/(2z-t)$.
One must have $1<k<a+1$ and $k\notin\mathbb Z$.
When $n=1$ the stronger inequality $k<a$ holds; in particular
$s=z-1$ is impossible for a primitive triangle.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:wedge}]
Set $r=W-Y=n(c-e)\ge n$ and $L=2-r/W$. Then $1<L<2$,
$X^2=rLW$ and $X^t<W^z$. In particular
\begin{equation}\label{eq:rl}
 W>(rL)^k,\qquad c+e=WL/n.
\end{equation}
The original equation divided by $n^s$ yields
$e^s\equiv n^a c^z\pmod{c+e}$, because $c+e\mid d^2$ and $t\ge2$.
Cancel the unit $e^s$, use $c\equiv-e$, and multiply by $2^a$.
Since $2ne\equiv-r$ we obtain
\begin{equation}\label{eq:gapmod}
 c+e\mid (-1)^s r^a-2^a .
\end{equation}

\smallskip\noindent\emph{First exclusion.}
Suppose $k\ge a+1$. Then $t/z\ge4/3$ and
$X/W<W^{-1/4}\le5^{-1/4}$. Thus $Y/W>2/3$ and $L>5/3$.
If $r\ge2$, \eqref{eq:rl} gives
\[
 c+e>r^a L^{a+2}>2r^a\ge r^a+2^a .
\]
For $r=1$ one has $n=1$. Also $W>(2-1/W)^{a+1}>(5/3)^{a+1}>a+1$,
where the last inequality follows by induction starting at $a=1$.
Bernoulli's inequality gives
$W>2^{a+1}(1-(a+1)/(2W))>2^a$ and so $c+e=2W-1>2^a+1$.
It follows from~\eqref{eq:gapmod} that $r=2$ and $s$ is even.

Now $X^2=4(W-1)$, whence $X=2u$, $Y=u^2-1$, $W=u^2+1$.
If $n=1$ then $u$ is even and Lu's theorem~\cite{Lu} applies.
Otherwise $n=2$ since $n\mid r$. By~\eqref{eq:norm},
$e_2^s=2^a$ and $e_2$ contains the full dyadic part of the even
primitive leg $e$, divisible by four. Thus $2s\le a$.
Reducing $(2u)^t=(1+u^2)^z-(1-u^2)^s$ modulo $u^4$
gives $u^2\mid z+s$ since $t\ge4$. But $z+s=a+2s\le2a$ and
$u^2=W-1>(10/3)^{a+1}-1>2a$, a contradiction.

\smallskip\noindent\emph{Primitive improvement.}
Take $n=1$ and suppose $k\ge a$. If $a=1$ then
$c+e=W+Y>r+2$ as $Y>1$. For $a\ge2$ we again have $L>5/3$.
When $r\ge2$,
$c+e>r^a L^{a+1}>r^a+2^a$ by~\eqref{eq:rl}.
When $r=1$, $W>(5/3)^a>a$ and Bernoulli gives
$W>2^a(1-a/(2W))>2^{a-1}$. Using this lower bound once
again in the same inequality gives $W>2^a-a$. Thus
$2W-1>2^a+1$ for $a\ge3$, using integrality and $2^a>2a$.
For $a=2$ use $W\ge5$. In each case~\eqref{eq:gapmod}
requires $r=2$ and $s$ even, already excluded by Lu's theorem.

\smallskip\noindent\emph{Second exclusion.}
Suppose $k$ is integral. By the first part $2\le k\le a$.
If $k$ is odd, $t/z=2k/(k+1)$ reduces to denominator $(k+1)/2$.
Lemma~\ref{lem:spacing} gives $a<z/\gcd(t,z)=(k+1)/2$,
a contradiction. For $k$ even write $t=2kj$, $z=(k+1)j$
with $j\ge1$ integral. Put $x=r/(2W)$, $f=(1-x)^{-k}$ and
$\theta=Y^s/W^z<W^{-a}$. Taking the positive $j$th root of
$X^t=W^z(1-\theta)$ gives
\[
 (2r)^k=Wf(1-\theta)^{1/j},\qquad
 D=(2r)^k-W-kr/2\in\mathbb Z .
\]
Thus $D=A-B$, where
\[
 A=W(f-1-kx),\qquad
 0<B=Wf\big(1-(1-\theta)^{1/j}\big)\le W f\theta<f/W .
\]
As above $L>5/3$. For $r=1$ one has $x\le1/10$ by $W\ge5$.
For $r\ge2$, \eqref{eq:rl} gives
$x<(3/5)^k/(2r^{k-1})<1/10$. Also $kx\le3/10$:
use this bound for $k=2$ and $kx<k(3/5)^k/2$ for $k\ge4$.
Hence $f\le10/7$ by Bernoulli's inequality.
Taylor's formula with second derivative bounded at the two endpoints gives
\[
 \frac{k(k+1)r^2}{8W}\le A
 \le\frac{k(k+1)r^2}{8W}(1-x)^{-k-2}
 <\frac{k(k+1)}{2^{k+3}}(10/9)^{2k+2}<1.
\]
Here $W>(2r)^k(1-x)^k$, and the last expression is below one at
$k=2,4$ and decreases for integral $k\ge4$, by the ratio
$50(k+2)/(81k)$. For $k\ge4$ or $r\ge2$ we have $A>B$ since
$k(k+1)r^2/8>10/7$. This contradicts the integrality of $D$.
For $k=2,r=1$ one still has $B<10/(7W)<1$, so $D=0$,
forcing $W=3$, impossible.
\end{proof}

\section{Degree of the positive branch}\label{sec:branch}
Fix $1\le s<z<t$ and put $h_0=\gcd(t,z)$, $q=t/h_0$, $\ell=z/h_0$.
Use the indeterminate $w=W^{-1/q}$ and put
\[
 X=w^{-\ell}D,\quad Y=w^{-q}T,\quad u=w^{q(z-s)},\quad v=w^{2(q-\ell)}.
\]
At the branch in question
\begin{equation}\label{branch}
 D^t-1+u(1-vD^2)^{s/2}=0,\qquad T=(1-vD^2)^{1/2},
 \qquad D(0)=T(0)=1.
\end{equation}
At $w=0$ the derivative of the left side of the first equation with
respect to $D$ equals $t$. The square root is the branch taking value one.
The implicit function theorem gives convergent series with rational
coefficients. Indeed at each successive order the new coefficient of
$D$ is multiplied by $t$ and that of $T$ in $T^2=1-vD^2$ by two.
Both are therefore obtained using rational arithmetic. Positive solutions with large $W$ are on this branch
since $1-W^{s-z}<X^t/W^z<1$ and $Y/W>0$.

\subsection{A norm obstruction for polynomial systems}
The following extension also gives a short degree argument for
\eqref{branch}. Use positive integral weights $(\ell,q,q)$
on $(X,Y,W)$, where $\ell=z/\gcd(t,z)$ and $q=t/\gcd(t,z)$.
Thus $\ell<q$. Weighted degree is the maximum of
$i\ell+(j+h)q$ on terms $X^iY^jW^h$; the zero polynomial is allowed
at every upper bound.

\begin{theorem}\label{thm:weighted}
Let $1\le z<t$, $m\ge2$, $D\ge1$ be integers with $m\nmid D$.
Let $P,Q\in\mathbb Z[X,Y,W]$ have weighted degrees strictly below
$m\ell$ and $t\ell$, respectively. The positive integral solutions of
\begin{equation}\label{eq:weighted}
 D X^m+Y^m=W^m+P(X,Y,W),\qquad
 X^t=W^z+Q(X,Y,W)
\end{equation}
form an effectively computable finite set. No coprimality is required.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
Write $X=w^{-\ell}U$, $Y=w^{-q}V$, $W=w^{-q}$.
After clearing powers of $w$, the system becomes
\[
 V^m=1-Dw^{m(q-\ell)}U^m+\widetilde P,
 \qquad U^t=1+\widetilde Q ,
\]
where $\widetilde P=w^{mq}P$, $\widetilde Q=w^{t\ell}Q$
after substitution. The former is divisible by $w^{m(q-\ell)+1}$,
the latter by $w$. Every term of $P$ has total $X,Y$ degree at
most $m-1$, and every term of $Q$ has degree at most $t-1$.

For positive solutions with $W\ge1$, set $H=\max(1,U,V)$.
Let $C_P,C_Q$ be the sums of the absolute coefficients.
If $H=V$ then $H^m\le1+C_P H^{m-1}$, since the term in $D$
is negative, and if $H=U$ then $H^t\le1+C_Q H^{t-1}$.
Thus $H\le H_0=1+C_P+C_Q$. In particular the scaled equations give
$U,V\to1$ effectively as $w\to0^+$. For instance
$|U-1|\le|U^t-1|\le w C_Q H_0^{t-1}$, and
$|V-1|\le w(DH_0^m+C_P H_0^{m-1})$.

The Jacobian in $U,V$ at $(w,U,V)=(0,1,1)$ is invertible.
The branch has convergent rational power series, by recursive
coefficient comparison using divisors $t,m$. Its coordinates
$X,Y$ are integral over $\mathbb Z[W]$. Indeed the $X^t$ relation
lowers total $X,Y$ degree. The $Y^m$ relation lowers that degree
or preserves it while decreasing the $Y$ exponent. These reductions
terminate in the span of the $mt$ monomials $X^iY^j$ with $i<t$,
$j<m$. The finite module criterion for integrality applies.

Let $K=\mathbb Q(W,X,Y)$ in the field of Laurent series of this
branch. Sending $w$ to $\xi w$ for $\xi^q=1$ gives $q$ distinct
embeddings over $\mathbb Q(W)$, since the leading factors of $X$
are the distinct $\xi^{-\ell}$. If these were all the embeddings,
the norm of $W-Y$ would have leading term, up to sign,
\[
    (D/m)^q W^{m\ell-(m-1)q}.
\]
Indeed $1-V=(D/m)w^{m(q-\ell)}(1+O(w))$, and the product of the
root-of-unity factors is a sign. This nonzero norm belongs to
$\mathbb Z[W]$ by integral closedness. A negative exponent is
impossible, and otherwise the leading coefficient is nonintegral
since $m\nmid D$. Thus $[K:\mathbb Q(W)]>q$.

In fact the degree is a multiple of $q$, so is at least $2q$.
At $w=0$ all $mt$ choices $U^t=1$, $V^m=1$ are simple and
lift to distinct branches in $\mathbb C((w))$. These exhaust the
geometric solutions over $\mathbb Q(W)$: the algebra defined by the
two relations has dimension at most $mt$ by the reductions above,
and therefore has at most $mt$ distinct maps to an algebraic closure
of $\mathbb C((w))$ over $\mathbb Q(W)$. In particular all embeddings
of $K$ take values in $\mathbb C((w))$. Substitution $w\mapsto\xi w$
for a primitive $q$th root $\xi$ permutes them in orbits of size $q$
by the nonzero leading coefficients of $X$. Separability identifies
their count with the degree. When $m=2$ and $\gcd(t,z)=1$, the
upper and lower bounds therefore both equal $2t$.

\smallskip\noindent\emph{Construction and effective separation.}
Of the $mt$ spanning monomials, at least $q+1$ are independent over
$\mathbb Q(W)$, since the image
$\mathbb Q(W)[X(w),Y(w)]$ in the Laurent series field of the
chosen branch is a finite-dimensional domain over $\mathbb Q(W)$
and hence equals $K$. Denote their pole orders
in $w$ by $p_i$. Multiply each by $W^j$ for
$0\le j\le\lfloor(J-p_i)/q\rfloor$. The number of monomials is
$(1+1/q)J+O_{m,t}(1)>J+1$ for sufficiently large $J$.
Cancel the coefficients of $w^{-J},\ldots,1$ by rational linear
algebra and clear denominators. The resulting nontrivial polynomial
$F$ does not vanish identically, by independence. One need not
identify an independent set in advance. Take the entire spanning
list, with the same pole cutoff, for a $J$ large enough even for
the $q+1$ largest orders. Expand a basis of the cancellation space
one order at a time until one series has a nonzero coefficient.
The preceding argument guarantees termination at a positive order.

For clarity an effective analytic radius can be found without an
irreducibility computation. Let $G(w,U,V)$ be the pair of polynomial
left sides minus right sides and $J_0$ its Jacobian in $U,V$ at the
base point. The map $T=(U,V)-J_0^{-1}G$ fixes $(1,1)$ at $w=0$
and has zero spatial derivative there. Search rational
$0<\epsilon,R<1$ such that on the closed complex polydisc
$|w|\le R$, $|U-1|,|V-1|\le\epsilon$ the row sums of absolute
spatial derivatives of $T$ are below $1/2$ and
$\|T(w,1,1)-(1,1)\|_\infty<\epsilon/2$.
Use sums of absolute Taylor coefficients times the corresponding
radii. First decrease $\epsilon$ at $w=0$, then decrease $R$.
Contraction and uniform convergence of the iterates give a unique
analytic branch. Shrink $R$ once more using the positive-solution
bounds above. The triangle inequality on $|w|=R$ bounds $F$ by a
computable $M$, using $|U|,|V|\le1+\epsilon$.

If $c_b w^b$ is the first nonzero term, Cauchy's estimate bounds
the remaining series by $M(w/R)^{b+1}/(1-w/R)$ for $0<w<R$.
Halve $w$ from $R/2$ until this is below $|c_b|w^b/2$
and $3|c_b|w^b/2<1$. Both inequalities persist for smaller $w$.
Then $0<|F|<1$, impossible at integral points. Below the resulting
bound on $W$, the explicit $H_0$ also bounds $X,Y$ for each $W$.
\end{proof}

\begin{remark}
The norm proof works also for $m\mid D$ when
$m\ell<(m-1)q$. The nonintegrality criterion matters in the
complementary range. For example, taking $m=2,D=1$,
$P=0$ and $Q=-Y^s$ recovers the case $s<z<t$ of~\eqref{sys}
including $t<2z$. The general statement also allows mixed terms,
such as $m=3$, $D=2$, $z=4$, $t=7$, $P=XY$ and
$Q=X^3Y^2-W^3$. Their weighted degrees are $11<12$ and $26<28$.
\end{remark}

\subsection{Several scales and a bound independent of the field}
A branch argument also gives a bound for algebraic integers.
Laurent~\cite{Laurent} obtains a field-independent height bound
on plane curves with a specified factorization at infinity and
only one real root of the leading polynomial. Here we select one
real branch by positivity, permit several scales in the coordinates
and allow other real or complex conjugates. The restriction concerns
the fraction of the height carried by the selected conjugates.

Fix $b\ge1$, integers $1\le z_i<t_i$ for $1\le i\le b$, and $m\ge2$.
Let $q$ be the least common multiple of the reduced denominators
of $z_i/t_i$ and $\ell_i=qz_i/t_i$. Assign weights
$(\ell_1,\ldots,\ell_b,q,q)$ to $(X_1,\ldots,X_b,Y,W)$.
Use polynomials with integral coefficients in all these coordinates
and the system
\begin{equation}\label{manysystem}
 X_i^{t_i}=W^{z_i}+Q_i\quad(1\le i\le b),\qquad Y^m=W^m-P,
\end{equation}
where $\deg_w Q_i<qz_i$ and $\deg_w P<mq$.
For any nonzero polynomial $B$ let $c(B)$ denote its top
weighted part evaluated with all coordinates equal to one.
This integer is allowed to vanish.

\begin{theorem}[A height bound from one positive branch]\label{thm:many}
Suppose one of the following tests holds.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item $P\ne0$, $c(P)\ne0$, and either $m\nmid c(P)$ or
$\deg_w P<(m-1)q$.
\item For some $i$, $Q_i\ne0$, $c(Q_i)\ne0$ and, writing
$g_i=\gcd(t_i,z_i)$, either $g_i\nmid c(Q_i)$ or
$\deg_w Q_i<q(z_i-z_i/g_i)$.
\end{enumerate}
Let the coordinates lie in a number field $L$ and $W$ be an algebraic
integer. For a fixed rational $1/2<\theta\le1$ suppose that
\begin{equation}\label{positivity}
 \sum_{\sigma\in\mathcal G}\log^+|\sigma W|
 \ge \theta\sum_{\sigma:L\hookrightarrow\mathbb C}\log^+|\sigma W|,
\end{equation}
where $\mathcal G$ consists of embeddings at which all coordinates
are real and strictly positive, and $\log^+s=\log\max(1,s)$.
Then all coordinates have absolute logarithmic height bounded
effectively in terms only of the system and $\theta$.
For any given degree bound the set of such points is effectively
computable and finite.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:many}]
The monomials $\prod X_i^{a_i}Y^j$ with $a_i<t_i$, $j<m$ span
the algebra over $\mathbb Z[W]$. Substituting for any forbidden
power strictly decreases weighted degree in the variables other
than $W$, giving termination. Thus all coordinates are integral
over $\mathbb Z[W]$, and at a solution they are algebraic integers.

At an arbitrary embedding put $R=\max(1,|W|^{1/q})$, suppressing
$\sigma$ in the notation. Let $H$ be the maximum of $R$,
the $|X_i|^{1/\ell_i}$ and $|Y|^{1/q}$. If $H>R$, the equation
for a coordinate attaining $H$ gives
$H^a\le R^a+C H^{a-1}$ with $a=qz_i$ or $mq$ and $C$ the
maximum coefficient sum in absolute value of $P,Q_i$.
As $H^a-R^a\ge (H-R)H^{a-1}$, we have $H\le R+C$ everywhere.

Set $W=w^{-q}$, $X_i=w^{-\ell_i}U_i$, $Y=w^{-q}V$.
After clearing powers of $w$ the limiting equations at zero are
$U_i^{t_i}=1$, $V^m=1$. There are $m\prod t_i$ simple branches
in $\mathbb C((w))$, attaining the spanning bound above.
All embeddings over $\mathbb Q(W)$ of the field of the branch
with $U_i(0)=V(0)=1$ are therefore among these branches.
Its series have rational coefficients. At positive real solutions
with large $W$ take $w=W^{-1/q}>0$. The bound on $H$ shows
that the scaled perturbations are $O(w)$ with computable constants.
For $u>0$ and $a\ge1$ integral, $|u-1|\le |u^a-1|$,
so these solutions follow the selected branch. The contraction
construction of Theorem~\ref{thm:weighted} applies verbatim with
$b+1$ variables and diagonal initial Jacobian, giving an effective
neighbourhood of uniqueness and coefficient bounds.

Substitution $w\mapsto\omega w$ for a primitive $q$th root
$\omega$ permutes the embeddings of the branch in orbits of
size $q$, since $\gcd(q,\ell_1,\ldots,\ell_b)=1$ by minimality.
The degree is therefore a multiple of $q$. In case (i) the series
of $W-Y$ starts with
\[
           \frac{c(P)}m\, w^{(m-1)q-\deg_w P}.
\]
In case (ii), $X_i^{t_i/g_i}-W^{z_i/g_i}$ starts with
\[
           \frac{c(Q_i)}{g_i}\,w^{q(z_i-z_i/g_i)-\deg_w Q_i}.
\]
These follow by expanding at one, with all lower weighted terms
of strictly higher order in $w$. If the degree were exactly $q$,
the norm of the indicated difference would be a nonzero
polynomial in $\mathbb Z[W]$ with leading coefficient equal,
up to sign, to the $q$th power of the displayed fraction,
and degree the negative of the displayed exponent of $w$.
The respective tests preclude this. Thus the degree is at least $2q$.

Choose a rational $\beta$ with $(1-\theta)/\theta<\beta<1$.
For $J$ sufficiently large one can find a polynomial $F$ of
weight at most $J$ with integer coefficients whose expansion
on the selected branch starts at some finite order
$e\ge\lceil\beta J\rceil$. Indeed the span contains $2q$
monomials independent over $\mathbb Q(W)$. Multiplication by
all allowed nonnegative powers of $W$ gives at least
$2J-O(1)$ independent monomials over $\mathbb Q$,
where the constant is bounded using the largest weight in
the spanning list. There are only $J+\lceil\beta J\rceil$
coefficients to cancel. The search on the full list and the
Cauchy remainder bound in Theorem~\ref{thm:weighted} give an
effective $F$ and $W_0>1$ such that on the positive branch for
$W>W_0$ we have $0<|F|\le C_1 W^{-\beta J/q}$.

By the bound on $H$, enlarging $C_1$ effectively also gives
\[
 |F|\le C_1 R^{-\beta J}\quad(\sigma\in\mathcal G),
 \qquad |F|\le C_1 R^J\quad(\sigma\notin\mathcal G).
\]
If $F$ vanishes at the solution, each positive conjugate has
$W\le W_0$, so \eqref{positivity} gives $h(W)\le\log W_0/\theta$.
Otherwise take the absolute norm to $\mathbb Q$. It is a nonzero
integer, and its log divided by $[L:\mathbb Q]$ gives
\[
 0\le\log C_1+\frac{J}{q}\big(1-\theta-\beta\theta\big)h(W).
\]
This bounds $h(W)$ since the coefficient is negative.
The other height bounds follow by taking means in $H\le R+C$.
For degree at most $D$, each conjugate of an integral coordinate
of height $\le B$ has modulus $\le e^{DB}$. The elementary
symmetric functions now bound every coefficient of its monic
minimal polynomial, giving a finite enumeration. To test the
height condition exactly, clear the denominator of $\theta$ and
compare products of positive real algebraic numbers.
\end{proof}

\begin{corollary}\label{cor:algebraic}
For fixed $1\le s<z<t$, solutions of~\eqref{sys} in totally
positive algebraic integers have effectively bounded absolute
height independently of their field.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:algebraic}]
Use $b=1$, $P=X^2$, $m=2$, $Q_1=-Y^s$, $\theta=1$.
Here $c(P)=1$, so test (i) applies.
\end{proof}

The second test covers some systems with $m\mid c(P)$.
For instance take $P=2X^2$, $m=2$, $t=6$, $z=4$, $Q_1=W$.
One cannot remove the obstruction altogether. For $m=t=2$,
$z=1$, $P=2X^2-1$, $Q_1=0$, the choices
$W=X^2$, $Y=X^2-1$ give positive integral solutions for every
integer $X\ge2$. The preceding height conclusion makes no
finiteness claim over the union of fields of unbounded degree.

\section{An effective Runge construction}
\begin{proof}[Proof of Theorem~\ref{eff}]
By Lemma~\ref{order} only finitely many exponent triples occur,
and $s>z$ is a bounded search. For $s<z<t$ apply
Theorem~\ref{thm:weighted} as in the preceding remark.
We record more precise radii for the certificates below.
On the positive branch choose the polynomial with leading term
$c_e w^e$, $e>0$, as constructed in that theorem.
For effectivity choose rational $\epsilon\in(0,1)$ and $R>0$
sufficiently small that
\begin{align}
 1+R^{2(q-\ell)}(1+\epsilon)^2&< (27/20)^2<2,\label{r1}\\
 R^{q(z-s)}(27/20)^s&<2t\epsilon+1-(1+\epsilon)^t.\label{r2}
\end{align}
The last right side is positive for small $\epsilon$. On
$|D-1|\le\epsilon$, $|w|\le R$, the square root in \eqref{branch}
is analytic and bounded by $27/20$. On the boundary in $D$,
the linear term of $D^t-1$ minus the sum of the bounds for the
higher terms gives the right side of \eqref{r2}. Rouch\'e's
theorem, first comparing with the linear term and then with $D^t-1$,
gives a unique simple root inside the disc for every such $w$.
It is analytic by local uniqueness. A positive solution with
$0<w\le R$ has $0<D<1$ and $1-D^t<w^{q(z-s)}$.
Since $1-(1-\epsilon)^t\ge2t\epsilon+1-(1+\epsilon)^t$,
it must be this root.

On $|w|=R$ we now have a computable bound $M$ by the triangle
inequality. For $0<w<R$ Cauchy's estimate bounds the remainder
after $c_e w^e$ by $M(w/R)^{e+1}/(1-w/R)$. Halve $w$ from $R/2$
until this is less than $|c_e|w^e/2$ and $3|c_e|w^e/2<1$.
Both comparisons persist for smaller positive $w$.
If $w_*$ is the first successful value, every $W\ge w_*^{-q}$
would now give a polynomial value strictly between zero and one in
absolute value. A nonzero integer cannot have absolute value less than one.
This gives a computable upper bound on $W$ and proves finiteness.
\end{proof}

\section{Certificates through exponent eight}
\label{sec:certs}
For uniformity we now use the possibly nonminimal parameter
$w=W^{-1/t}$, replacing $q,\ell$ by $t,z$ in \eqref{branch}
and \eqref{r1}--\eqref{r2}. Set $h=t(z-s)$ and $\nu=2(t-z)$.
A certificate is a list of integer coefficients $\gamma_{ijk}$ of
\[
 P=\sum\gamma_{ijk}X^iW^j Y^k
  =\sum\gamma_{ijk}w^{-p}D^iT^k,\qquad p=iz+t(j+k).
\]
Write $J=\max p$. The lists in the supplement use $0\le i<t$,
$0\le k\le1$. No independence assertion about these particular
monomials is required. The first nonzero coefficient is checked
directly. The lists were found by reducing the integer lattice of
cancellations with additional coordinates penalizing the first
positive coefficients at the target radius. The search and its
rounding choices play no part in verification.

\subsection{Exact expansion}
Put $L=1-D^t$. Then $L=u(1-v(1-L)^{2/t})^{s/2}$ and
\[
 D^iT^k=(1-L)^{i/t}(1-v(1-L)^{2/t})^{k/2}.
\]
For $r=0$ the coefficient of $u^r v^m$ is $(-1)^m\binom{k/2}{m}$.
For $r\ge1$ it is
\[
 \frac{(-1)^{r+m}}r\binom{(i+2m)/t-1}{r-1}
 \left[\frac it\binom{(k+sr)/2}{m}
       +\frac kt\binom{(k+sr)/2-1}{m-1}\right],
\]
with negative lower index interpreted as zero. Indeed Lagrange
inversion differentiates the displayed expression with respect to
$L$, multiplies by $(1-v(1-L)^{2/t})^{sr/2}$ and extracts
$[L^{r-1}v^m]/r$. The two differentiated factors give the two
terms above. Add contributions with $hr+\nu m-p=b$ to obtain $c_b=[w^b]P$.
For example, the certificate for $(1,5,9)$ is
\[
\begin{aligned}
 P={}& X^2+4WY-6W^2+32X^5Y-128X^5W\\
     &-256X^3W^2Y+384X^3W^3+256XW^4Y-256XW^5 .
\end{aligned}
\]
Here $J=50$ and $P=-5w^{14}/128+O(w^{15})$.

\subsection{Bounds and separation from zero}
Use $\epsilon=1/10$ for $t\le8$ and $1/20$ otherwise. Start with
$R=3/5$ for $z\le3$ and $4/5$ otherwise. Decrease in steps of
$1/100$ until \eqref{r2} holds and verify \eqref{r1}. For each
list let $U$ be the scale recorded in thousandths, checked to satisfy
$40000U^t>1$ and $U<R$. Thus all $W>40000$ correspond to $0<w<U$.
For $K=300$ set
\[
 M=\sum |\gamma_{ijk}|(1+\epsilon)^i(27/20)^kR^{-p},
 \quad E(x)=M\frac{(x/R)^{K+1}}{1-x/R},\quad
 V=\sum_{b=1}^{K}|c_b|U^b+E(U).
\]
The verifier checks that $c_{-J}=\cdots=c_0=0$, that some
$c_e\ne0$ with $1\le e\le K$, and that $V<1$. The series
is analytic after cancellation and $M$ bounds it on $|w|=R$.
Consequently $|P|\le V$ by Cauchy's estimate, so integrality forces
$P=0$.

Take the first such $e$. On $0<w\le U$, put $x=w/U$.
The normalized function $P/w^e$ differs from
$\sum_{j=0}^{K-e} c_{e+j}U^j x^j$ by at most $E(U)/U^e$,
since $E(w)/w^e$ increases. Evaluate this polynomial by interval
Horner arithmetic on $[0,1]$, with all endpoints rounded outwards
to multiples of $2^{-240}$. Specifically, on $[l,r]\subset[0,1]$
the product with $[a,b]$ is enclosed by
$[\min(al,ar),\max(bl,br)]$. Add the coefficient interval at every
step and enlarge by the tail bound at the end. Discard the interval
if zero is excluded. Otherwise, if $l>0$, the only possible integers
are
\[
 \max(40001,\lceil(Ur)^{-t}\rceil)\le W\le\lfloor(Ul)^{-t}\rfloor .
\]
Discard an empty range. For at most three integers test the equations
directly. Bisect all other intervals, including any unresolved interval
starting at zero. The complete traversal terminates with the counts
in Table~\ref{ledger}. Closed intervals may duplicate a boundary.

\begin{table}[ht]
\centering
\caption{Exact checks by hypotenuse exponent. Columns give the number of
lists, total monomials, largest weight, largest rounded bound, visited
intervals and direct checks above $40000$.}\label{ledger}
\begin{tabular}{rrrrrrr}
\toprule
$z$&Lists&Terms&$\max J$&$\max\lceil 10^6 V\rceil$&Intervals&Checks\\
\midrule
2&1&28&16&1&1&0\\
3&4&106&29&1&4&0\\
4&7&254&46&33&161&11\\
5&16&665&74&205&282&19\\
6&15&770&95&67369&229&14\\
7&36&2262&121&1198&918&43\\
8&35&2676&151&371487&797&44\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{eight}]
For $s>z$, Lemma~\ref{order} gives $n=1$ and $W\le22$.
In Euclid's parametrization $W=u^2+v^2$ the larger parameter
$u$ is at most four. The coprime pairs of opposite parity are
$(2,1),(3,2),(4,1)$, giving hypotenuses $5,13,17$.
For the last two the larger leg $b$ is $12,15$ respectively,
and $b^9>W^8$, hence $b^{z+1}>W^z$ for $z\le8$.
For $W=5$, $4^7>5^6$, leaving $z=7,8$.
The power of four must have exponent $z+1$ since $4^{10}>5^8$.
But $5^z-4^{z+1}$ equals $12589$ or $128481$; the former is prime
to three and the latter is divisible by three only once.
 By Lemmas~\ref{order} and~\ref{lem:spacing} the following list covers the rest, retaining $z=2$ as a redundant check
\[
 2\le z\le8,\qquad z<t<2z,\qquad z-z/\gcd(t,z)<s<z .
\]
There are $114$ signatures. The following counts specify the
part of the ledger needed for this proof.
\[
\begin{array}{c|rrrrrrr|r}
 z&2&3&4&5&6&7&8&\text{total}\\ \hline
 \text{initial}&1&4&7&16&15&36&35&114\\
 k\ge a+1 &1&3&4&8&9&14&15&54\\
 k\in\mathbb Z,\ k<a+1&0&1&0&1&1&1&0&4\\
 \text{remaining}&0&0&3&7&5&21&20&56
\end{array}
\]
Indeed for each $z<t<2z$ the integers $a$ run from $1$ to
$z/\gcd(t,z)-1$. In the first exclusion take the minimum of
this upper endpoint and $\lfloor k\rfloor-1$, where $k=t/(2z-t)$.
For integral $k$ exclude all remaining $a$ at that $t$.
In particular for $z=3$, $t=4,5$ give $k=2,5$ respectively,
which proves the assertion through three without the certificates.
For the remaining 56 signatures use the following checks, performed
also on the other 58 as a redundancy. For each $2\le W\le40000$ start at the
greatest integer $X$ with $X^t<W^z$ and descend while
$X^t+W^s>W^z$. At each step test whether $Y=\lfloor\sqrt{W^2-X^2}\rfloor$
satisfies both equations. A smaller $X$ cannot work once the strict
inequality fails. No solution occurs. For $W>40000$ the certificates
in the supplement give the bounds and interval checks above. In each
direct test in this range the initial $X$ already satisfies
$(X-1)^t+W^s<W^z$, checked exactly, and the two equations fail to
hold together. The $2392$ visited intervals result in $131$ such tests.
All cases are exhausted.
\end{proof}

As an independent arithmetic check, Euclid's parametrization gives
$58\,732$ integer right triangles up to interchange of the legs
through $W=40000$, including all scales. Testing both orientations
again found no exception. A separate expansion by iteration of the
two defining power series modulo $1\,000\,003$ agreed on all
$45\,171$ coefficients through order $300$, including the polar
parts. The proof uses the rational calculation.

\section{The dihedral input and local estimates}\label{sec:height}
The normalized equation has two terms of size close to $c^z$.
Only one carries the scale. To compare the cost of its primes in
the two possible orderings, we record the estimates separately for
the small term and the two large terms.

Put $A=e_1^s$. Use either ordering of the two terms $c^z$ and $-d^tn^g$ as $B,C$, so $A=B+C$. Set
\[
 H=z\log c,\qquad \theta=A/c^z<c^{s-z}\le1/c.
\]
Thus $A$ is smallest in modulus. To avoid confusing the hypotenuse with the contact in~\cite{B}, we write $h$ for a contact and $h'$ for its derivative bound.

To state the input precisely, take the six marks on the dihedral
cover of~\cite[(3.1)--(3.2)]{B},
\[
 r^2=-B/C,\qquad U^3=(1+r)/(1-r),\qquad
 L(U)=(1-U,\zeta-\zeta^2 U),\qquad P_U=[L(U)],
\]
where $\zeta$ is a primitive cube root of unity. Since $BC<0$, $r$
is real and nonzero. Rationality of $P_U$ would give $|U|=1$
by conjugating the two coordinates, contrary to $|1+r|\ne|1-r|$
\cite[Lemma~3.1]{B}. The six lines $P_\omega$ with $\omega^6=1$
are the flags. Those with $\omega^3=1$ are short and those with
$\omega^3=-1$ long. Their respective charges per unit weight are
$S_j=\tfrac12\log(2/\sqrt3)+\tfrac j2\log3$ for $j=0,1$.

Fix a Galois number field $E$ containing the entire fibre. At a
place $\nu\mid p$, write $v$ for the valuation normalized by
$v(p)=1$. In a unimodular integral basis $(\mathbf a,\mathbf b)$
with $[\mathbf a]$ the chosen line, write the mark as
$[\mathbf a+\sigma\mathbf b]$ when $\sigma$ is integral. Here
$h,h'$ are lower bounds on $v(\sigma),v(\partial\sigma)$.
The symbol $\partial$ denotes the first-order coefficient of
\cite[\S4.3]{B}. For a compatible multiplicative lift $\langle u\rangle$
and $\xi=p-\langle p\rangle$, the algebraic lift of $u$ has expansion
$\langle u\rangle+\xi\partial u$ modulo $\xi^2$.
Write $\partial\log u=(\partial u)/u$ for $u\ne0$.

The profile has two layers on $[1,2)$ and one on $[2,5)$, with
measure $dz'/z'^2$ in the frequency variable $z'$. Its total mass
is $13/10$. At a place and mark we fix one basis and one weight
$w\ge0$ across the profile. Only flags at finitely many places
receive positive weight. Let $g_\nu$ be a lower bound on the local
integral in units of $\log p$, after subtracting $wS_j$ for a
weighted flag and dividing by the mass~\cite[(4.2)]{B}.
The finite correction $\delta_\nu$ is
\[
 \begin{cases}
 (\min(v(1+r),v(1-r))-\min(0,v(r)))/3 & p=2,\\
 \min(1/2,v(1-U)) & p=3,\ v(U)\ge0,\\
 0&\text{otherwise}.
 \end{cases}
\]
Let a bar denote the mean over the six marks and
put $G_p=\sum_{\nu\mid p}([E_\nu:\mathbb Q_p]/[E:\mathbb Q])
\overline{g_\nu+\delta_\nu}$. Each local assertion below specifies
a lower bound attainable with these conventions.

\begin{hypothesis}[$\mathsf D$]\label{hyp:D}
We assume the following inputs of OpenAI for the indicated cover
and for either ordering of $B,C$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item The global comparison~\cite[Lemma~3.2 and (4.3)--(4.6)]{B}
holds for the simultaneous local choices described below,
\begin{equation}\label{eq:height}
 \sum_p G_p\log p < H/6+R_D(\theta,1-\theta,1)+\tfrac14\log3-.256040 .
\end{equation}
Here $R_D=\tfrac12\log Z$, where $Z$ is the unique positive root
of $Z^3=3\theta^{2/3}Z+4-2\theta$. The last two arguments of
$R_D$ are interchangeable.
\item We use the first-order rules of~\cite[Lemma~4.1]{B},
the chart and weight tests of~\cite[(4.8)--(4.10), (5.2), (6.2)
and Lemmas~5.1--5.2]{B}, and the contact estimates of
\cite[Lemma~6.3]{B}. In particular, when $v(\partial\sigma)\ge-\ell$
with $\ell\ge0$, weight zero allows gain at least $-5\ell/13$,
increased by $(5/13)\min\{\ell,1/2\}$ at two and by
$(4/13)\min\{\ell,1/3\}$ at three.
\item We assume the unit and high-order estimates of
\cite[Lemmas~5.3, 6.1 and 6.4]{B}, together with the low-order
tests for $C$ at two and three in the latter two lemmas and their
proofs. We use each with its own local order restrictions.
\end{enumerate}
\end{hypothesis}
In particular the low orders in $A$ and $B$ that fall outside
these estimates require the arguments given here. Through Section~\ref{sec:multiples} we assume $\mathsf D$ and consider
exceptions with $s<z$. The separate application at $s>z$ uses
$\mathsf D^+$ in Section~\ref{sec:combine}.

Write
\[
 \alpha=.146745,\qquad \beta=.0537725,\qquad
 \Delta=\alpha+\beta-1/6,\qquad \kappa_s=\max\{0,5(3-s)/39\}.
\]
In the estimates below put $\tau_p=7/78$ at $p=3$ and $0$ elsewhere. We bound the corrected gain $G_p+\tau_p$, so $\tau_3$ is charged exactly once. At a prime dividing $ABC$ let $m$ be the valuation of the unique divisible term.

\subsection{Primes of the small term}
A prime in this term need not supply a positive multiple of its
valuation. We need an upper bound for the loss, which vanishes at
ordinary primes as soon as the order reaches three.

\begin{lemma}\label{lem:A}
For $p\mid A$, we may take $G_p+\tau_p\ge-\kappa_s$. At $p=2$ dividing $A$ we may instead take $G_2\ge4/13$. If $p\nmid ABC$, then $G_p+\tau_p\ge0$ is available.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:A}]
The unit cases follow from~\cite[Lemmas 5.3 and 6.4]{B}. For $p>3$, $m\ge3$, Lemma 5.3 there gives zero gain. For $m=1,2$, the two factors of $1-r^2=A/C$ have valuations $0,m$ in some order, so one of $U,1/U$, denoted $U_0$, has valuation $m/3$. Here all extensions obtained by taking the square and cube roots
are tame since $p>3$. By~\cite[Lemma~4.1]{B} the product rule holds
for compatible lifts and changing a lift alters its logarithmic
coefficient by an integral element. In a tame field an integral $u$ satisfies $v(\partial u)\ge v(u)-1$ and unramified integral elements have integral coefficients. Polynomial differentiation at integral arguments is valid modulo an integral error. In particular, passing to an integral chart of a matrix with unramified entries and unit determinant preserves a nonpositive lower bound on the coefficient. These facts give $v(\partial U_0)\ge m/3-1$ and the same lower bound in the chart. At weight zero, $\ell=1-m/3$ costs $5\ell/13$ by~\cite[Lemma 5.2]{B}, at most $\kappa_s$ since $m\ge s$.

At $3$, $m\ge3$ is covered by~\cite[Lemma 6.4]{B}. For $m=1,2$ the square root $r$ is unramified since $r^2\equiv1\bmod3$. Here $U_0^3$ has valuation $m$ and its logarithmic coefficient has valuation at least $-1$ by the tame rule. With compatible lifts, $\partial\log(U_0^3)=3\partial\log U_0$. Consequently $v(\partial U_0)\ge m/3-2$. The ratio of the two coordinates in the chart of (6.2) of~\cite{B} has coefficient of valuation at least $\min\{-1/2,m/3-3/2\}$, using $U_0\equiv0$ in the residue field. The height correction is zero. With $\ell=3/2-m/3$ the loss is at most
\[
 5\ell/13-4/39=7/78+5(1-m/3)/13 .
\]

At $2$, if $e_1$ is even it contains the full even part of $e$, hence $m\ge2$. For $m\ge3$ apply~\cite[Lemma 6.1]{B}. For $m=2$, put $r=1+2q$. Then $q^2+q+A/(4C)=0$ reduces to the separable $q^2+q+1$. The elements $q,1+q$ are unramified units. It follows that $v(1\pm r)=1$ and $U^3$ is an unramified unit. Its cube roots are again unramified. The matrix defining $L$ has unit determinant at $2$, so the chart has integral first-order coefficient. The weight-zero gain is nonnegative, and the additional height correction is $1/3>4/13$.
\end{proof}

\subsection{High orders in the measured terms}
In the two large terms the gain must grow with the valuation.
The estimates below separate this linear growth from a correction
paid at most once for each prime.

For $m\ge4$ the estimates in~\cite[Lemmas 5.3, 6.1 and 6.4]{B} give
\begin{equation}\label{eq:baseline}
 G_p+\tau_p\ \ge\
 \begin{cases}
 \alpha m-.09902 & (p\mid B),\\
 \beta m-.01061 & (p\mid C).
 \end{cases}
\end{equation}
Indeed the costs are $4(\alpha-.12199)$ and $4(\beta-.05112)$. At $2$ one may add $.3065$ for $B$ and $.3097$ for $C$. At order three the prime matters. At $2$ and $3$ the
corrected targets are $3(.12199)$ and $3(.05112)$, with savings
$.2383,.3081$ at $2$. At $p>3$ the respective targets are only
$3(.09989)$ and $3(.04202)$ by~\cite[(5.1), Lemma~5.3]{B}. We retain
this distinction at the primes of the scale.

\begin{lemma}\label{lem:high}
For $p>3$ dividing $C$ with $m\ge7$, the cost $.01061$ may be removed. For $p>3$ dividing $B$ the cost $.09902$ can be replaced by $\eta$ as follows.
\begin{center}
\begin{tabular}{c|rrrrrr}
\toprule
lower bound on $m$ & 6 & 7 & 8 & 9 & 10 & 11\\
$\eta$ & $.084$ & $.069$ & $.059$ & $.051$ & $.045$ & $.0405$\\
\bottomrule
\end{tabular}
\end{center}
For $p=3$ dividing $B$ with $m\ge11$ one may take $G_3\ge\alpha m$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:high}]
For $p>3$, put $h=m/2$, $h'=h-1$. These are the contact and first-order bound in~\cite[Lemma 5.3]{B}. Use the short flag $j=0$ for $B$ and the long flag $j=1$ for $C$. The isolated test~\cite[(5.2)]{B}, for weight $w$ with $1\le z_1=\min(2,h'/w)\le2\le z_2=h/w\le5$, gives the gain
\[
 \frac{10}{13}\left[
 w\left(\log(z_1z_2)-\tfrac12\log10-S_j\right)
 +2w-\tfrac12wz_1-h/5\right].
\]
For $C$ and $m\ge7$, take $w=.34h$. Then $z_1=2$, $z_2=50/17$ and~\cite[(5.4)]{B} gives a gain greater than $.107545h=\beta m$ by linear scaling.
For $B$, put $w=h/2$, so $z_1=2(1-1/h)$, $z_2=2$. Subtracting the expression with $z_1=2$ gives the bound
\[
 G_p\ge .29349h+F(h),\qquad
 F(h)=\frac{1+h\log(1-1/h)}{2.6}.
\]
Indeed $.29349$ is the short-flag unit increment of~\cite[Lemma 5.1]{B}. The expansion $2.6 F(h)=-\sum_{j\ge1}h^{-j}/(j+1)$ makes monotonicity explicit. Substitution at the six left endpoints gives the table.
At $3$, \cite[Lemma 6.3]{B} gives $h=m/2-3/2\ge4$, $h'=h-1$ and correction $1/2$ for the short flag. Using isolated tests, which are lower bounds even in the presence of overlapping slots, gives
\[
 G_3\ge\alpha m+1/2-(3/2)(.29349)-.059>\alpha m .
\]
\end{proof}

\subsection{Low orders in either measured term}
The scale may introduce a prime with small valuation even when
the exponent on the leg is large. The bound for $C$ keeps the first
two orders separate. This distinction is needed when we sum over
the primes of $n$.

\begin{lemma}\label{lem:low}
At primes dividing $C$ we have $G_p+\tau_p\ge\beta m-\chi_m$, where
\[
 \chi_1=.2461,\quad \chi_2=2\beta,\quad \chi_3=.03526,\quad \chi_m=.01061\quad(m\ge4).
\]
At primes dividing $B$, $G_p+\tau_p\ge\alpha m-.75$ holds for every $m\ge1$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:low}]
For $m\ge3$ use~\eqref{eq:baseline} and the order-three estimates, observing that
$3(\beta-.04202)=.0352575<.03526$ and
$3(\alpha-.09989)=.140565<.141$. At $p>3$, $m=1,2$, the flag chart has contact $m/2$ and bound $m/2-1$, even at these low orders. With zero weight the loss is at most $5(1-m/2)/13$ by~\cite[Lemma 5.2]{B}. This suffices since $\beta+5/26<.2461$.

For $C$ at $2$ the corrected gains at $m=1,2$ are at least $1/26,5/26$ by~\cite[Lemma 6.1]{B}. At $3$ the proof of~\cite[Lemma 6.4]{B} gives $G_3\ge-11/39,-7/78$, respectively. Adding $\tau_3$ gives $-5/26,0$.

We detail the low orders in $B$ because only the long flag is needed at these orders in the repunit application of~\cite{B}. At $2$, $v(r)=m/2$. From $r^2=-B/C$ and the compatible logarithmic rule, $v(\partial r)\ge m/2-2$. In $(1-r)U^3=1+r$, the coefficient of $\partial r$ is $-(1+U^3)=-2/(1-r)$, of valuation one. Thus $v(\partial U)\ge\min(0,m/2-1)$. The same bound holds in an integral chart, and the zero-weight test of Lemma 5.2 gives nonnegative gain.

At $3$, $r$ is tame, $v(r)=m/2$ and $v(\partial r)\ge m/2-1$. The unit $U$ reduces to $1$ and $v(\partial U)\ge m/2-2$. Set $b=v(1-U)$. Since $v(U^3-1)=m/2<3/2$, expansion about $1$ gives $b=m/6<1/2$. Put $\rho=\zeta-\zeta^2$. The integral chart
\[
 S=\frac{\zeta-\zeta^2U}{1-U}=\zeta^2+\frac{\rho}{1-U}
\]
has $v(S-\zeta^2)=1/2-b$. Apply the integral polynomial rule to $(S-\zeta^2)(1-U)=\rho$ before division. Since $v(\partial\rho),v(\partial(\zeta^2))\ge-1/2$, we find
\[
 v(\partial S)\ge\min\{-1/2-b,\,1/2-2b+m/2-2\}\ge-4/3.
\]
The zero-weight test with $\ell=4/3$ gives $G_3\ge-5\ell/13+4/39$ even on dropping the nonnegative height correction. This suffices since $2\alpha+20/39-4/39<.75$.
\end{proof}

\section{A uniform range and its finite part}\label{sec:range}
We first bound $z$ without imposing a lower bound on the size of
the triangle. After that step an upper bound on $c$ leads to a
finite calculation even though $n$ is free.

Use first $B=c^z$ and $C=-d^t n^g$. For $z\ge4$ let $\eta_z$ be the smallest cost allowed for order at least $z$ by~\eqref{eq:baseline} and Lemma~\ref{lem:high}, and let $\xi_t=.01061$ for $t<7$ and $0$ otherwise. For $p\mid n$, define $m_p=g\,v_p(n)$ and put
\[
 \mathcal C(n)=\sum_{p\mid n}\chi_{m_p}\log p .
\]
At primes of $d$, a cost $\xi_t$ is valid even at $2,3$ when $\xi_t>0$. If $t\ge7$ the cost is zero for $p>3$ only, and we therefore specify the small-prime adjustment below.

\paragraph{Adjustment at three.}
At $2\mid d$ the saving $.3097$ absorbs $.01061$. At $3\mid d$ with $m=t v_3(d)\ge7$, the long flag has contact $h=(m-1)/2$, derivative bound $h-1$ and zero height correction by~\cite[Lemma 6.3]{B}. For $m\ge8$ the isolated long test gives $G_3\ge .107545h=\beta m-\beta$, and $\tau_3>\beta$. At $m=7$, start at $h=2$ with bound $1$ and gain $4(.05112)$ and add one increment $.107545$ by~\cite[Lemma 5.1]{B}. Then $4(.05112)+.107545+\tau_3>7\beta$. Thus the same zero cost holds after adding $\tau_3$.

\begin{proposition}\label{prop:master}
For $z\ge4$ under $\mathsf D$,
\begin{equation}\label{eq:master}
 (\Delta z-\eta_z-\xi_t)\log c
 <K(c)+\kappa_s\log e_1+\mathcal C(n),\qquad
 K(c)=\begin{cases}.464& c\le20\,000,\\ .350&c>20\,000.\end{cases}
\end{equation}
If $s\ge3$ and every $m_p$ for $p\mid n$ is at least three, one can subtract $.299\log2$ on the right.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:master}]
Sum the local lower bounds with their $\log p$ factors. The positive contributions are $\alpha H+\beta(H+\log(1-\theta))$. For $c,d,e_1$ the deductions involve the logarithms of their radicals, bounded by $\log c,\log c,\log e_1$ respectively. Only one $\tau_3$ is charged. If $s\ge3$ and all $m_p\ge3$, the even term gives at least $4/13$ in $A$ or a saving of at least $.3081$ in $C$ relative to~\eqref{eq:baseline} and the indicated order-three targets. If $\xi_t=0$ and $2\mid d$, the available saving relative to $\beta m$ is $.3097-.01061=.29909$. Thus we can save at least $.299$ in every case.

For $0<\theta<1/5$, $R_D<.313$ by~\cite[Lemma 7.2]{B}, or directly by substituting $Z=1.87$ in the cubic and using $\theta^{2/3}<.3421$ and monotonicity of $4-2\theta+3\theta^{2/3}Z$ on this interval. For $c>20\,000$, $\theta^{2/3}<.0025$ and $1.589^3>4+3(.0025)(1.589)$ imply $R_D<.232$. Thus
\[
 R_D-.256040+(1/4+7/78)\log3-\beta\log(1-\theta)<K(c).
\]
Indeed we may even replace $\beta$ by $\alpha$ here, using $-\alpha\log(1-\theta)<.0001$ in the large range. Equation~\eqref{eq:height} proves the result.
\end{proof}

\begin{corollary}\label{cor:range}
Under $\mathsf D$ we have $z\le19$ for all exceptions in Lemma~\ref{lem:normal}. If $c>20\,000$ then $z\le9$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:range}]
Since $\operatorname{rad}(n)\mid e_2$ and each cost $\chi_m$ is at most $\kappa_1=10/39$, the last two terms in~\eqref{eq:master} sum to at most $\kappa_1\log c$. For $z\ge20$ this would require
\[
 (20\Delta-.09902-.01061-10/39)\log5<.464,
\]
which is false. For $z\ge10$ and $c>20\,000$, the inequality would require
$(10\Delta-.045-10/39)\log(20\,000)<.350$, also false.
\end{proof}

\subsection{The bounded checks}
\begin{lemma}[Finite height ranges, computer-assisted]\label{r6:box}
For the exponents in Corollary~\ref{cor:range}, no exception occurs
for $n=1$, $s\le2$, $c\le10^6$, or for $n>1$, $c\le20\,000$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:box}]
We enumerate the triples by $a=u^2-v^2,b=2uv,c=u^2+v^2$ with coprime $u>v>0$ of opposite parity, in both orders of the legs. This parametrization follows by splitting the coprime factors $(c+a)/2,(c-a)/2$ of $(b/2)^2$ with $a$ odd. The limits are $u\le\lfloor\sqrt{C_0}\rfloor$ and $v\le\min(u-1,\lfloor\sqrt{C_0-u^2}\rfloor)$ at threshold $C_0$.

For $n=1$ we restrict the enumeration to $s\le2$. For each $3\le z\le19$ it suffices to test the largest $d^t<c^z$ with $z<t<2z$, if one exists. Any earlier power is at most $c^z/d$, while the required value exceeds $4c^z/5$. The two possible differences are $e$ and $e^2$.

For $n>1$ we run over $1\le s<z\le19$ with $z\ge3$. For each prime power $p^v$ exactly dividing $e$, omit it from $e_2$ or include it in full. Inclusion is allowed if and only if $(z-s)\mid sv$ and then contributes $p^{sv/(z-s)}$ to $n$. Discard the empty choice.

To see that this accounts for every scale, write $e=\prod_i p_i^{v_i}$
and put $J=\{i:(z-s)\mid sv_i\}$. The choices are in bijection with
nonempty subsets $I\subseteq J$. Explicitly,
\[
   e_2=\prod_{i\in I}p_i^{v_i},\qquad
   n=\prod_{i\in I}p_i^{sv_i/(z-s)},\qquad e_1=e/e_2 .
\]
Different subsets have different supports, and a partial prime power
in $e_2$ would violate $\gcd(e_1,e_2)=1$. Thus the number of choices
for fixed $d,e,s,z$ is $2^{|J|}-1$. For each such split, start at $d^z$ and multiply successively by $dn$ to generate $d^t n^{t-z}$ for $z<t<2z$. Stop at the first strict excess over $c^z-e_1^s$.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Case & $C_0$ & triples & comparisons & hits\\
\midrule
$n=1$ & $1\,000\,000$ & $159\,139$ & $2\,273\,870$ & 0\\
$n>1$ & $20\,000$ & $3\,186$ & $2\,608\,678$ & 0\\
\bottomrule
\end{tabular}
\end{center}
The table reports a computer-assisted check. The primitive count
includes two comparisons for every admissible maximal power, one for
each value of $s$. In the second row each multiplication counts once,
including a first overshoot, because the multiplier $dn$ is strictly
larger than one. The second line contains $2\,208\,045$ oriented choices of triple, $s,z$ and split. Thus from now on $c>10^6$ for the primitive argument with $s\le2$ and $c>20\,000$ for the argument on multiples.
\end{proof}

\section{Changing the measured terms}
The first ordering bounds the exponent uniformly. To narrow the
list further we give the better rate to the term whose base is $d$.
The cost of that choice depends on how much of the term comes from
$n$, which is why we retained the exact split of $e$.

\begin{lemma}[Comparison with the larger exponent in the measured term]\label{r6:cost}
Under $\mathsf D$, with $z\ge4$ and $c>20\,000$, the split
in~\eqref{eq:norm} satisfies~\eqref{eq:other} with the rates in the
table below. The constant $.350$ can be replaced by $.189$ if $n=1$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:cost}]
We now put $B=-d^tn^g$, $C=c^z$. Use $z\ge4$ and $c>20\,000$. The choices below give $\eta$ as a cost per prime of $d$, $\xi$ per prime of $c$, and a possible extra term $\epsilon_3\log3$.
\begin{center}
\begin{tabular}{cccc}
\toprule
conditions & $\eta$ & $\xi$ & $\epsilon_3$\\
\midrule
$z\ge4$ & $.09902$ & $.01061$ & $0$\\
$z\ge6,\ t\ge8$ & $.059$ & $.01061$ & $.041$\\
$z\ge7,\ t\ge10$ & $.045$ & $0$ & $.055$\\
$z\ge7,\ t\ge11$ & $.0405$ & $0$ & $0$\\
$z=6,\ t=11$ & $.0405$ & $.01061$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The entries for $p>3$ follow from~\eqref{eq:baseline} and Lemma~\ref{lem:high}. There is no cost at $2,3$ on $c$ since $(c,6)=1$. For $3\mid d$, we may pay $.09902-\eta$ in addition to $\eta$ or use Lemma~\ref{lem:high} if $t\ge11$. For $2\mid d$ the excess gain is at least $.3065-.09902+\eta\ge.2314$.
For $p\mid n$ let $\omega=.75$ by Lemma~\ref{lem:low} or, if $g\ge4$, let $\omega=.09902$ by~\eqref{eq:baseline}.
For $g=3$ we could take $.141$ instead. Summing now gives
\begin{equation}\label{eq:other}
 (\Delta z-\eta z/t-\xi)\log c
 <.350+\epsilon_3\log3+\kappa_s\log e_1+\omega\log n.
\end{equation}
Here $\log d<(z/t)\log c$ and $\operatorname{rad}(n)\le n$. If $n=1$, the saving at $2$ is at least $.2314$ in $B$ or $4/13$ in $A$. In this case replace $.350$ in~\eqref{eq:other} by $.189$, since
\[
 .2321-.256040+(1/4+7/78)\log3-.2314\log2<.189 .
\]
\end{proof}

\section{Primitive triples}\label{sec:prim}
\begin{proof}[Proof of Proposition~\ref{thm:prim}]
We assume $n=1$ and $s\le2$ throughout this section.
Lemmas~\ref{lem:normal} and \ref{lem:spacing} give $(z,t)=1$. By Section~\ref{sec:range}, $z\le9$ and $c>10^6$, so $\log c>13.81$. In particular $d<c^{z/(z+1)}<c/2$ and $e>\sqrt3 c/2$.

\par\smallskip\noindent\textit{The two smallest gaps.}\quad
When $t-z$ is one or two the Pythagorean identity permits
cancellation modulo $e$ or $e^2$. All inverses used in these
congruences exist since $e$ is prime to both $c$ and $d$.

Suppose $t=z+1$. Since $d^t=c^z-e^s>c^z/2$, one has $d^2>c^{3/2}/2>2c$ and $e<c-1$. Modulo $e$ we have $d^2\equiv c^2$ and $d^t\equiv c^z$. For $t$ even this gives $e\mid c-1$, contradicting $e<c-1<2e$. For $z$ even it gives $e\mid d-1$, contradicting $1<d<e$.

Hence $t\ge z+2$. If $s=1$ and $z=9$, use the fourth row of the table preceding~\eqref{eq:other}, namely the row with $t\ge11$, and move $\kappa_1\log c$ to the left. That side exceeds
\[
 (9\Delta-.0405\cdot9/11-10/39)13.81>.208,
\]
whereas the right side is $.189$. For $s=2$ and $z\ge6$ the second row gives the same contradiction since
\[
 (6\Delta-.059\cdot6/8-.01061-5/39)13.81>.276
 >.235>.189+.041\log3 .
\]
Indeed $\Delta z-.059z/(z+2)$ increases for $z\ge6$. Thus $z\le8$ for $s=1$ and $z\le5$ for $s=2$.

If $t=z+2$ then both are odd by coprimality, $d<c^{4/5}<c/10$, and $e>.99c$. Modulo $e^2$, $d^2\equiv c^2$ implies
\[
 1-e^s c^{-z}=d^t c^{-z}\equiv cd .
\]
For $s=2$ this contradicts $1<cd<e^2$. For $s=1$ the integer $L=(cd-1)/e$ satisfies $L\equiv-c^{-z}\pmod e$. Since $cd\equiv1$ and $c^4\equiv1\pmod e$, the residue $c^{-z}$ equals $c$ or $d$ modulo $e$. Yet $0<L<c/9$ and both $L+d$ and $L+c-e$ are strictly between $0$ and $e$.

\par\smallskip\noindent\textit{An integral remainder.}\quad
For larger gaps we compare the powers of the two Euclidean
parameters. Dividing the binomial expansion by a suitable power
of the larger parameter leaves an integer, while the smaller
parameter controls its absolute value.

For $t\ge z+3$ use
\[
 c=(u^2+v^2)/k,\qquad d=2uv/k,\qquad e=(u^2-v^2)/k,
 \qquad u>v\ge1,\qquad k\in\{1,2\}.
\]
When $d$ is even use the usual parameters with $k=1$. Otherwise take their sum and difference as $u,v$ and put $k=2$. In the surviving range,
\[
 d/c<c^{-(t-z)/t}<.03,\qquad v/u=d/(c+e)<.03,\qquad u>900.
\]
For $r=2z-t>0$, $d<c^{z/t}$ gives
\[
 v<\tfrac12 k^{1-z/t}(1+(v/u)^2)^{z/t}u^{r/t}<\tfrac34 u^{r/t}.
\]
Define $a_0=2\lfloor t/2\rfloor$ and $j=z-a_0/2+1$. Multiply $d^t+e^s=c^z$ by $k^z/u^{a_0}$. The term $2^t k^{z-t}u^{t-a_0}v^t$ is integral including at $k=2$. The first $j$ terms in the expansion of $(u^2+v^2)^z/u^{a_0}$ are also integral. Indeed a term with index $i$ contains $u^{2z-2i-a_0}$.
This exponent is nonnegative through $i=j-1$ and equals $-2$ at
$i=j$. After moving the term involving $e^s$ to the same side we see that
\[
 T=\sum_{i=j}^{z}\binom zi\frac{v^{2i}}{u^{2i-2j+2}}
       - k^{z-s}\frac{(u^2-v^2)^s}{u^{a_0}}
\]
is an integer. In all fourteen signatures one has $a_0-2s\ge2$ and
$\binom zj900^{a_0-2s-2}>2^{z-s}$, so the first summand alone exceeds the subtracted term. The ratio of successive summands is at most $8(.03)^2$. Therefore
\begin{equation}\label{eq:tail}
 0<T<1.01\binom zj(3/4)^{2j}u^{2jr/t-2}.
\end{equation}
For the following twelve cases $jr<t$ and the upper bound at $u=900$ is less than $.54$. Both inequalities reduce to integer comparisons by raising the positive quantities to $t$ and clearing denominators.
\begin{center}
\begin{tabular}{ccl}
\toprule
$s$ & $z$ & $t$ excluded by~\eqref{eq:tail}\\
\midrule
1 & 4 & 7\\
1 & 5 & 8, 9\\
1 & 6 & 11\\
1 & 7 & 11, 12, 13\\
1 & 8 & 13, 15\\
2 & 4 & 7\\
2 & 5 & 8, 9\\
\bottomrule
\end{tabular}
\end{center}
No integer satisfies this bound. It remains to treat $(s,z,t)=(1,7,10),(1,8,11)$.

\par\smallskip\noindent\textit{The signature with exponents 1, 7, 10.}\quad
Here the larger exponent is even. Replacing $d^{10}$ by
$(c^2-e^2)^5$ removes $d$ modulo $e^2$, so the small difference
$c-e$ controls the remaining congruence.

Modulo $e^2$, $d^{10}=c^7-e$ gives $c^3-1+ec^{-7}\equiv0$. Thus $c^3\equiv1\pmod e$ and $c^{-7}\equiv c^2\pmod e$. With $b_0=c-e$ we get
\[
 b_0^3-1+4e b_0^2\equiv0\pmod {e^2}.
\]
However $0<b_0=d^2/(c+e)<c^{2/5}$ and $e>.99c$. The left side is positive and smaller than $e^2$, since $c^{6/5}+4c^{9/5}<(.99c)^2$ for $c>10^6$.

\par\smallskip\noindent\textit{The signature with exponents 1, 8, 11.}\quad
This time the odd exponent leaves an extra factor of $d$. We use
the congruence to define an integer $K$ of size about $c^{2/11}$.
The first two corrections to $K^4$ will determine a bounded
difference between a square and sixteen times a cube.

Modulo $e^2$, $d^{11}=c^8-e$ gives $d^3\equiv1-ec^{-8}$. Hence $d^3\equiv1\pmod e$, $c^{-8}\equiv d^{-8}\equiv d\pmod e$. Define three integers
\[
 K=\frac{d^3+ed-1}{e^2},\qquad P=K^4-d-4K,\qquad B_0=P^2-16K^3 .
\]
We estimate the last one. The local weight is no longer needed. For the remainder of this case let $Y$ denote a normalized auxiliary variable, as the full sides are absent. Put $w=c^{-1/11}<.3$, $D_0=dw^8$ and $Y=Kw^2$. Then
$1-w^{77}<D_0^{11}=1-e/c^8<1$, so $1-w^{77}<D_0<1$. From $e=c\sqrt{1-D_0^2 w^6}$,
\[
 Y=F_w(D_0),\qquad
 F_w(D)=\frac{D^3-w^{24}}{1-D^2w^6}
        +\frac{w^5D}{\sqrt{1-D^2w^6}}.
\]
Define $L=1+w^5+w^6+w^{11}/2+w^{12}$ and $V=L+w^{17}$. Then
\begin{equation}\label{eq:trunc}
 L<Y<V<1.01 .
\end{equation}
Indeed the derivative is
\[
 F_w'(D)=\frac{3D^2-D^4w^6-2Dw^{30}}{(1-D^2w^6)^2}
       +\frac{w^5}{(1-D^2w^6)^{3/2}},
\]
between $0$ and $6$ on $[1-w^{77},1]$. The geometric and binomial series give
\[
 \tfrac38 w^{17}-\frac{w^{24}}{1-w^6}
 \le F_w(1)-L
 \le w^{17}\frac{3/8+w}{1-w^6}.
\]
For the upper bound use that the coefficients of $(1-x)^{-1/2}$ from degree two onwards are at most $3/8$. The lower bound exceeds $6w^{77}$ and the upper one is below $w^{17}$. This proves~\eqref{eq:trunc}.

Put $R(X)=(X^4-1-4w^6 X)/w^5$. It increases on $[L,V]$, and $R(L)>0$. Thus
\[
 R(L)<w^3P=R(Y)+(1-D_0)w^{-5}<R(V)+w^{72}.
\]
We claim that
\begin{equation}\label{eq:box}
 32+47w<B_0<32+51w .
\end{equation}
For an exact certificate, use $w^6B_0=(w^3P)^2-16Y^3$. Expanding
\[
 R(L)^2-16V^3-32w^6-47w^7
\]
gives nonnegative coefficients with coefficient $1$ in degree seven. In the polynomial
\[
 32w^6+51w^7-(R(V)+w^{72})^2+16L^3=\sum_i a_iw^i
\]
all degrees below seven vanish, $a_7=3$, and $\sum_{a_i<0}|a_i|(.3)^{i-7}<2.695$. Thus both polynomials are positive. The last inequality follows by substituting $3/10$ into the sum of the absolute values of the negative terms after division by $w^7$.

By~\eqref{eq:box}, $33\le B_0\le47$ and $w>1/51$. Hence $10\le K<3000$ from $1<Y<1.01$. Reduction modulo $16$ leaves $B_0\in\{33,36,41\}$, since
a square is congruent to $0,1,4$ or $9$. For a remaining value $b$
start with the integers $10\le K<3000$. At each odd prime $p$ in
increasing order retain $K$ precisely when
\[
  (16K^3+b)\bmod p\in\{i^2\bmod p:0\le i\le (p-1)/2\}.
\]
The set on the right contains every square residue, including zero.
The entries below count survivors after all odd primes through the
indicated endpoint.
\[
\begin{array}{c|rrrrrrr}
 b\backslash p&7&13&19&29&37&43&47\\ \hline
 33&514&198&79&21&4&1&0\\
 36&170&50&7&0&0&0&0\\
 41&1025&386&156&39&8&1&0
\end{array}
\]
At $43$ the remaining pairs $(b,K)$ are $(33,466)$ and $(41,1180)$.
Both fail at $47$. Every integral square would have survived each
test.
\end{proof}

\section{Proof for multiples}\label{sec:multiples}
\begin{proof}[Proof of Proposition~\ref{thm:mult}]
We assume $n>1$. By Corollary~\ref{cor:range} and the finite checks, $3\le z\le9$ and $c>20\,000$. The cost $\mathcal C(n)$ in~\eqref{eq:master} is small whenever the exact power relation in~\eqref{eq:norm} forces a high valuation in $e_2$.

\par\smallskip\noindent\textit{Removing the top exponent.}\quad
The exponent $z=9$ is still allowed by the first comparison.
We treat it along with the neighboring values because the relation
$e_2^s=n^{z-s}$ gives the same saving for several pairs $(s,z)$.

Suppose $s\ge2$ and $7\le z\le9$. We claim that outside $s=4,z=8,g=1$ one has
\[
 \mathcal C(n)\le(5/39)\log e_2.
\]
If $m_p\ge2$ then $\chi_{m_p}\le2\beta<5/39$. If $m_p=1$ then $g=v_p(n)=1$ and $v_p(e_2)=z/s-1$ is a positive integer. Unless $z=2s$, it is at least two, and $.2461<2(5/39)$. In the stated range the only even $z$ is $8$, proving the claim. But then~\eqref{eq:master} would imply
\[
 (7\Delta-.069-5/39)\log(20\,000)<.350,
\]
which is false. Thus the one exceptional pattern here is $(s,z,t)=(4,8,9)$.

For $s=1,z=9$ we use the other ordering~\eqref{eq:other}. We have $e_2=n^8$ and $t\ge10$. In particular $\log e_1\le\log c-8\log n$. It would follow that
\[
 (9\Delta-.045\cdot9/10-\kappa_1)\log c+
 (8\kappa_1-.75)\log n
 <.350+.055\log3 .
\]
The first coefficient is positive and the second term alone exceeds the right side since $n\ge2$. This proves $z\le8$.

\par\smallskip\noindent\textit{The case of a large smaller exponent.}\quad
If $s$ is at least three, the primes of $e_1^s$ do not account
for a low order at an ordinary prime. The only possible loss of
this type comes from the scale.

Let $s\ge3$. Suppose first that all $m_p$ are at least three.
We have $\kappa_s=0$ and $\mathcal C(n)\le .03526\log e_2$.
For $z\ge5$ the saving at two in~\eqref{eq:master} gives
\[
 (5\Delta-.09902-.01061-.03526)\log(20\,000)+.299\log2<.350,
\]
but the left side exceeds $.448$. If $z=4$ and every $m_p\ge4$,
the cost is at most $.01061\log e_2$, and we obtain the equally
impossible inequality
\[
 (4\Delta-.09902-2(.01061))\log(20\,000)+.299\log2<.350 .
\]

It remains to check $z=4$ with some $m_p=3$. Then $s=3$,
$n=e_2^3$ and $g=1$, so $t=5$. We estimate the two costs together.
Put $L=.01061$, $F=.03526-3L/5>0$. In the proof of
Proposition~\ref{prop:master} retain $L\log d$ in place of
$L\log c$. Since $d^5 e_2^3<c^4$ and
$d^2\ge2c-1>1.9c$, we have
\begin{align*}
 L\log d+\mathcal C(n)
 &\le (4L/5)\log c+ F\log e_2,\\
 \log e_2 &<\tfrac12\log c-\tfrac56\log(1.9).
\end{align*}
The saving at two is unchanged since every $m_p\ge3$. Consequently
\[
 (4\Delta-.09902-4L/5-F/2)\log c
 +.299\log2+(5F/6)\log(1.9)<.350 .
\]
The coefficient of $\log c$ exceeds $.01344$, and already at
$\log c=9.90$ the full left side exceeds $.355$. This last step
uses only the order-three rate $.04202$ at ordinary primes.

Thus some $p\mid n$ has $m_p\le2$. As $(z-s)v_p(n)=sv_p(e_2)$, we must have
\begin{equation}\label{eq:tiny}
 g\,s/(s,z)\le2 .
\end{equation}
For $4\le z\le6$ and $3\le s<z$, one first requires $s\mid2z$ by~\eqref{eq:tiny}. Indeed $s/(s,z)$ is either one or two. Thus $z=6$ and $s=3$ or $4$. At $s=3$ one has $g=1,2$ and Lemma~\ref{lem:spacing} removes $g=2$. At $s=4$ the remaining possibility is $(s,z,t)=(4,6,7)$.

For $(4,6,7)$ one has $n=e_2^2$. Thus $\mathcal C(n)\le2\beta\log e_2$ and $m_p\ge2$. The saving $.299\log2$ in~\eqref{eq:master} remains valid. Indeed if $2\mid n$, then $4\mid e_2$ and $m_2\ge4$. Otherwise $2$ occurs either in $d$ or in $A$ to order at least four. We get
\[
 (6\Delta-.084-2\beta)\log c+.299\log2+
 \big(2\beta\log c-\mathcal C(n)\big)<.350 .
\]
If $e_1>1$ the parenthesis is at least $2\beta\log2$. If $e_1=1$ and $e$ even, $v_2(e_2)\ge2$ while the cost at $2$ is only $.01061$, so the same lower bound holds. Either bound contradicts $\log c>9.90$. If $e_1=1$ and $e$ odd, even dropping the parenthesis gives $c<10^6$, since
\[
 (6\Delta-.084-2\beta)13.81+.299\log2>.350.
\]
Now $d$ is the even leg and the equation is $d^7 e^2+1=c^6$. For $20\,000<c\le10^6$ there are $155\,953$ triples in Section~\ref{sec:range}. Direct integer comparison gives no equality. This excludes $(4,6,7)$. The two surviving cases with $s\ge3$ both have $z=2s$, hence $e_2=n$.

\par\smallskip\noindent\textit{The remaining short exponents.}\quad
For the last two values of $s$ the spacing constraint already
forces the exponents of the two large terms to be coprime. We need
only decide which of the resulting pairs meet the height bound.

For $s=1,2$ use Lemma~\ref{lem:spacing}. If $s=2$ and $z=6$, only $t=7,11$ remain. For $t=11$ use the last row of~\eqref{eq:other} with $\omega=.09902$. As $e_2=n^2$ and $2\kappa_2>.09902$, the total cost of $e_1,n$ is at most $\kappa_2\log c$. But
\[
 (6\Delta-.0405\cdot 6/11-.01061-5/39)\log(20\,000)>.350.
\]
The remaining coprime pairs $z,t$ are exactly those retained in Proposition~\ref{thm:mult}. For $s=1$ their count is $\sum_{z=3}^8\varphi(z)=20$, with $\varphi$ Euler's totient. For $s=2$ we have $\sum_{z=3}^5\varphi(z)+1=9$.
\end{proof}

\begin{corollary}\label{cor:scale}
Under $\mathsf D$ every nonprimitive exception has a scale $n$ whose prime factors all divide the smaller-exponent leg. If that leg is squarefree, then only $z=2s$ or $z-s=1$ can occur among the surviving signatures.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:scale}]
The support statement follows from Lemma~\ref{lem:normal}. When $e$ is squarefree, choose any $p\mid n$. Then $(z-s)v_p(n)=s$. Hence $z-s\mid s$. For $s=1,2$ this gives the asserted alternatives, and for $s\ge3$ both remaining rows have $z=2s$.
\end{proof}

\begin{corollary}[Scale in the two largest short exponents]\label{stmt:r6:1}
Assume $\mathsf D$. For the two remaining signatures with $s=3,4$ one has
\[
 dn\equiv1\pmod{e_1^2},\qquad
 n^3>\tfrac12 c^{1+1/(2s+1)} .
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:1}]
Here $z=2s$, $t=2s+1$ and $e=e_1 n$. Since $c^2\equiv d^2\pmod{e_1^2}$, reduction of~\eqref{eq:norm} gives the congruence after cancellation. It implies $dn>e_1^2$ since $dn>1$. Also $d<c^{2s/(2s+1)}$ and $c>20\,000$, giving $d^2<c^2/2$ for $s\le4$. Hence $dn^3>e^2>c^2/2$.
\end{proof}

\section{Combining the two arguments}\label{sec:combine}
\begin{proof}[Proof of Theorem~\ref{thm:all}]
Suppose first $n>1$ and assume $\mathsf D$.
Lemma~\ref{order} and Proposition~\ref{thm:mult} give
$3\le z\le8$ and a unitary factorization $e=e_1e_2$.
To pass from the reduction back to the certified equation, multiply
\eqref{eq:norm} by $n^z$. Since $n^z e_1^s=(ne)^s$, this gives
\[
 (nd)^t+(ne)^s=(nc)^z,\qquad (nd)^2+(ne)^2=(nc)^2 .
\]
Every signature in Proposition~\ref{thm:mult} satisfies the strict
spacing condition of Section~\ref{sec:certs}. In particular the
cases $s=3,4$, where the reduced equations have the form
\[
 d^{2s+1}n+e_1^s=c^{2s},\qquad d^2+e_1^2n^2=c^2,
\]
require no bound on $n$. Theorem~\ref{eight} excludes them together
with the other 29 signatures. This proves (i).

For $n=1$ with $s\le2$, Lemmas~\ref{order} and~\ref{lem:normal}
give $s<z$ and $z\ge3$. Proposition~\ref{thm:prim} proves uniqueness
in this case. In fact Theorem~\ref{eight} applies as soon as the
two smallest gaps have been treated and the fourteen signatures
identified. The subsequent integral remainder proof is independent
of the Runge certificates. If $s\ge3$, an exception must have
$z\ge3$ as well, and $\mathsf B$ rules it out by coprimality. The
all-even case was proved after Lemma~\ref{lem:spacing}. This proves (ii).

For (iii), it remains to treat $n=1$, $s\ge3$ under $\mathsf D^+$.
By Theorem~\ref{eight} assume $z\ge9$. Choose
\[
 A=\min(d^t,e^s),\qquad B=c^z,\qquad C=-\max(d^t,e^s),\qquad
 \theta=A/c^z\le1/2 .
\]
These terms are relatively prime in pairs. If $s<z$, then
$e^s<c^{z-1}<c^z/2$, so $|C|=d^t$. If $s>z$, both leg powers have
exponent at least $z+1$. Equality $s=z$ is impossible. Thus all
positive orders in $A$ are at least three and those in $C$ at least
ten. There is no low-order cost. For $B$ Lemma~\ref{lem:high}
allows $.051\log c$, since $(c,6)=1$. For $C$ the adjustment at three
in Section~\ref{sec:range} applies, and the even leg gives the same
saving $.299\log2$ as in Proposition~\ref{prop:master}. Summation in
\eqref{eq:height}, keeping $\theta$ in the archimedean term, yields
\begin{align*}
 (\Delta z-.051)\log c+.299\log2
 &< R_D(\theta,1-\theta,1)-.256040\\
 &\quad +(1/4+7/78)\log3-\beta\log(1-\theta).
\end{align*}
At $Z=2$ the right side of the defining cubic for $Z$ is at most
$4+6(.63)<8$, since $(1/2)^{2/3}<.63$. Thus $R_D<\frac12\log2$.
The right side of the last inequality is bounded above by
$(1/2+\beta)\log2+(1/4+7/78)\log3-.256040<.502$.
The left side is at least $(9\Delta-.051)\log5+.299\log2>.615$.
This contradiction proves (iii).
\end{proof}

\section{Conclusions}
For every prescribed $Z$ the degree argument gives a terminating
calculation, and for $Z=8$ all the required certificates are explicit.
The dihedral input controls exponents beyond that range. A proof
independent of this input would require a different way to handle
unbounded $z$ or an independent justification of the applicable height
estimates. The bounded computation itself makes no assertion about such
estimates.

\section{Code and reproducibility}\label{sec:code}
The field-independent argument in Theorem~\ref{thm:many}
and Corollary~\ref{cor:algebraic} is analytic and algebraic.
It requires none of the numerical certificates for the integer problem.

Theorem~\ref{thm:weighted} and Proposition~\ref{prop:wedge} use no
programs. The complete ledger preserves the 58 redundant signatures
to permit direct comparison with the original computation.
The programs and certificates are in directory \path{II/} of the
Zenodo supplement~\cite{data}, DOI
\href{https://doi.org/10.5281/zenodo.25250981}{\mbox{10.5281/zenodo.25250981}}.
Run \texttt{bash run.sh} there with Python 3.10 or later and assertions
enabled for the two standard-library checks of the height reduction.
\begin{itemize}
\item \path{II/finite.py} enumerates the primitive and scaled ranges in
Section~\ref{sec:range}. It also checks $155\,953$ instances of
$d^7 e^2+1=c^6$ in Section~\ref{sec:multiples}.
\item \path{II/verify.py} checks rational logarithm bounds, the fourteen
signatures of Proposition~\ref{thm:prim}, the two polynomial signs in
\eqref{eq:box}, and the residue sieve through $47$. It enumerates the
31 signatures after the scale deductions. Its test involving
$3(\beta-.05112)$ applies at $2$ and $3$ only. The separate ordinary-prime
cost and the combined bound for $(3,4,5)$ are verified below.
\end{itemize}

In \path{II/tail/} run the following commands.
\begin{verbatim}
python3 verify.py 4 > replay.txt
diff -u full.txt replay.txt
python3 refinement.py
python3 independent.py
\end{verbatim}
\begin{itemize}
\item \path{II/tail/verify.py} generates the 114 signatures, checks the
small interval in $W$, and calls \path{II/tail/certify.py} on every
coefficient list in \path{II/tail/polys/}. The latter implements the
exact coefficient formula, rational Cauchy bound and 240-bit interval
test in Section~\ref{sec:certs}. A record $((p,i,j,k),v)$ means
$vX^iW^jY^k$ of weight $p=iz+t(j+k)$. The argument 4 sets the number
of worker processes. The ledger \path{II/tail/full.txt} records the
results in order of $z,s,t$, with the signature columns $s,z,t$.
\item \path{II/tail/refinement.py} checks the order-three costs, the
estimate for $(3,4,5)$, the final numerical comparison in
Theorem~\ref{thm:all}(iii), the totals in Table~\ref{ledger}, and the
inclusion of both reduced lists in the certified set.
\item \path{II/tail/independent.py} cross-checks the finite range by
Euclid's parametrization and the expansions modulo $1\,000\,003$.
This optional calculation uses NumPy. The certificate proof itself
uses only Python's standard library. The lattice search used to find
the supplied witnesses is unnecessary for their verification.
\end{itemize}
All calculations are finite. Neither the local analytic rules nor the
global spectral comparison is certified by these scripts.

\section*{Use of artificial intelligence}
ChatGPT and Codex were used to locate references, explore and review
arguments, search for polynomial witnesses, check finite calculations
and edit the exposition. No proof assistant was used to verify this article.


\begin{thebibliography}{99}

\bibitem{J} L. Je\'smanowicz, Several remarks on Pythagorean numbers (in Polish), \emph{Wiad. Mat.} \textbf{1} (1955/56), 196--202.

\bibitem{survey} M.-H. Le, R. Scott and R. Styer, A survey on the ternary purely exponential Diophantine equation $a^x+b^y=c^z$, \emph{Surv. Math. Appl.} \textbf{14} (2019), 109--140.

\bibitem{G} A. Ghadermarzi, On the exceptional solutions of Je\'smanowicz' conjecture, \href{https://arxiv.org/abs/2010.07705}{arXiv:2010.07705} (2020).

\bibitem{St} R. Styer, At most one solution to $a^x+b^y=c^z$ for some ranges of $a,b,c$, \href{https://hrcak.srce.hr/file/470066}{\emph{Glasnik Matemati\v cki} \textbf{59}(79) (2024), 277--298}.

\bibitem{FL} Y. Fujita and M. Le, A note on Je\'smanowicz' conjecture concerning nonprimitive Pythagorean triples, \href{https://doi.org/10.1017/S0004972720001148}{\emph{Bull. Aust. Math. Soc.} \textbf{104} (2021), 29--39}.

\bibitem{B} OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Beals-conjecture-and-primes-of-order-three-December-14-2026/paper.pdf}{\emph{Beal's conjecture and primes of order three}}, preprint, 14 December 2026.

\bibitem{H} OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/paper.pdf}{\emph{Absolute spectral height inequalities on the projective line}}, preprint, 14 December 2026.

\bibitem{Lean} OpenAI, \href{https://github.com/openai/math/blob/main/lean/docs/385.md}{\emph{Lean documentation for the Beal and Fermat theorems}}, Scope, December 2026.

\bibitem{Wu26} H. Wu, \emph{A finite verification of Je\'smanowicz' conjecture under $2\parallel mn$ for $n\le200$}, J. European Academy Open University (2026), \href{https://doi.org/10.71411/eaou.2026.v2i6.1660}{published article}.

\bibitem{Lu} W. T. Lu, On the Pythagorean numbers $4n^2-1$, $4n$ and $4n^2+1$ (in Chinese), \emph{Acta Sci. Natur. Univ. Szechuan} \textbf{2} (1959), 39--42. Statement and bibliographic data as recorded in \href{https://doi.org/10.1017/S0004972716000605}{Bull. Aust. Math. Soc., p.~6, equation (1.2) and reference~[9]}.

\bibitem{Le99} M. Le, A note on Je\'smanowicz' conjecture concerning Pythagorean triples, \href{https://doi.org/10.1017/S0004972700033177}{\emph{Bull. Austral. Math. Soc.} \textbf{59} (1999), 477--480}.

\bibitem{BT} F. Beukers and Sz. Tengely, An implementation of Runge's
method for Diophantine equations, \href{https://arxiv.org/abs/math/0512418}{arXiv:math/0512418} (2005).

\bibitem{Laurent} M. Laurent, \emph{Totally real integral points on a plane algebraic curve},
\href{https://doi.org/10.1090/crmp/036/15}{CRM Proc. Lecture Notes \textbf{36}, doi:10.1090/crmp/036/15}.

\bibitem{data} Santiago Pineda Montoya, \emph{Implications of Beal's conjecture and related Diophantine problems.
Computational supplement}, version 1.0.0, Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25250981}{doi:10.5281/zenodo.25250981}.

\end{thebibliography}
\end{document}